\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=159mm,top=24mm,bottom=26mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfglyphtounicode\input{glyphtounicode}\fi
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\hypersetup{
  pdflinkmargin=0.25pt,
  pdftitle={Setup-Free, NIZK-Free, Zero-Flooding Proactive Quantum-Safe Tight Threshold Signatures from Plain LWE},
  pdfauthor={Peiwei Wu, Qian Peng},
  pdfsubject={Threshold signing with coherent share queries and changes of committee and threshold},
  pdfkeywords={threshold signatures, proactive secret sharing, learning with errors, identifiable abort}
}
\title{Setup-Free, NIZK-Free, Zero-Flooding Proactive Quantum-Safe Tight Threshold Signatures from Plain LWE}
\author{Peiwei Wu, Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}}}
\date{2027-01-02}
\makeatletter
\renewcommand{\@maketitle}{
  \begin{center}
    \parbox{.82\linewidth}{\centering\LARGE\bfseries\hyphenpenalty=10000 \@title\par}\par
    \vspace{1em}
    {\large\@author\par}
    \vspace{.45em}
    \@date\par
  \end{center}
}
\makeatother
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newcommand{\secref}[1]{Section~\ref{sec:#1}}
\newcommand{\eprintref}[1]{\href{https://eprint.iacr.org/#1}{Cryptology ePrint Archive, #1}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\zref}[1]{\href{https://doi.org/10.5281/zenodo.#1}{doi:10.5281/zenodo.#1}}
\begin{document}
\maketitle
\begin{abstract}
At a change of epoch, the new committee may have a different threshold and
no signers in common with the old one. We construct proactive threshold
signatures that an offline verifier can check under the original verification
key without a directory of signer keys. Each signature carries the handoff
history. An outgoing quorum transfers the Shamir sharing without a separate
reconstruction of the secret. If a required board slot fails during transfer
or signing, a judge identifies a faulty activation with zero error, although
withholding can halt the protocol. Signing takes two rounds with a
message-independent first broadcast, or one round if the parties agree in
advance on the session, quorum and message.

We assume an honest initial dealer, an authenticated synchronous board,
confidential authenticated handoff channels, secure retirement and at most
$t-1$ exposed roles over the full lifetime of each committee of threshold
$t$. Mobile views have statistical privacy. We allow adaptive classical
disclosure of live state and coherent quantum queries for fresh signing
contributions. Distinct contributions from unexposed signers must match
distinct eligible calls. The construction needs no external reference string,
noninteractive zero-knowledge proof, random oracle, authentication tree or
noise flooding. The reduction uses one forward execution of the adversary
and one instance of decisional plain learning with errors at modulus
$q=\Theta(n^8\lceil\log_2 n\rceil^{17/2})$, with advantage loss $K=64/11$
and zero final additive error. The polynomial costs preclude practical use.
\end{abstract}

\section{Introduction and result}\label{sec:result}

If an outgoing signer fails to post a valid row of public images by the
handoff deadline, the judge can point to the offending slot on the board.
A verifier checking a signature years later has only the original key, the
message and the signature. What ties the new roster's shares to the same secret?

The difficulty is already present in one row. An equation between public
images modulo a power of two need not hold for the shares over their prime
field. The sender therefore signs records both for the row entries and for
the quotients obtained by dividing the integer differences by the field
prime. Each record binds its context and target
image $Y$; the signer uses a private integer representative $v$ with $Hv=Y$.
The verifier derives the quotient images; the file omits the quotients.
In the proof we can then check integer consistency one link at a time,
without multiplying interpolation weights along the history.

\begin{theorem}[Proactive threshold signing]\label{thm:main}
Let $n=\max(64,\lambda,N)$ for security parameter $\lambda$ and polynomial
roster bound $N$. Fix the initial ordered roster, threshold and signing mode.
Each committee incarnation may have any $m$ distinct endpoints and any
threshold $1\le t\le m\le N$. Under the communication and retirement
assumptions in \secref{model}, the following statements hold.
\begin{enumerate}
\item Honest signing is perfectly correct in two simultaneous-send rounds
with a message-independent first round, or in one simultaneous send for an
agreed view. The board judge has zero attribution error in signing and
transfer. Withholding may cause a halt.
\item Honest transfer preserves the binary secret $x$ and verification key
exactly. Uniform field draws yield a fresh Shamir sharing conditional on
the old states and proposal. Section~\ref{sec:movement} gives the sampling
bound for a strict polynomial clock.
\item For every clocked quantum polynomial-time (QPT) adversary in
\secref{game}, a uniform quantum decision algorithm $\mathcal D$ uses one
classical single-secret decision-LWE input and one forward execution of the
adversary, with
\begin{equation}\label{eq:bound}
 \Pr[\mathsf{Bad}]\le \frac{64}{11}
 \left|\Pr[\mathcal D(\mathsf{LWE})=1]-\Pr[\mathcal D(\mathsf{Unif})=1]\right|+0.
\end{equation}
The joint event covers contribution counting under coherent queries,
unauthorized histories, master and share recovery, binding and witnessed
sharing inconsistency. The finite budget eventually covers every fixed
polynomial schedule. The coefficient concerns advantage, not running time.
\item The sole computational assumption for negligible win probability is
the hardness against QPT algorithms of decisional plain LWE with the exact
unconditioned distribution of \secref{params}. Its modulus satisfies
$q=\Theta(n^8\lceil\log_2 n\rceil^{17/2})=\widetilde{\Theta}(n^8)$.
\end{enumerate}
\end{theorem}

Every role uses the same direct signature equation for a linear image.
Setup-free means no external common reference string (CRS); it does not
remove the initial dealer. The algorithms use neither NIZK nor quasi-adaptive
NIZK (QA-NIZK), neither a classical nor a quantum random oracle (ROM or
QROM), and no authentication tree. In particular, coherent access is to the
share algorithm, not a hash oracle. Real signers draw uniform tags; the
hidden simultaneous array exists only in the reduction. No party floods
residuals with extra noise. The statistical comparisons incur nonzero costs:
the zero in \eqref{eq:bound} concerns the final reduction, not perfect
independence of mobile views. We bound their trace distance in
\eqref{eq:privacy}.

\subsection{Communication and exposure model}\label{sec:model}

An honest initial dealer sends private states confidentially and disappears.
No dealer assists a transfer. An authenticated synchronous common board
provides one immutable slot per required sender, a deadline, a canonical
order and authenticated omissions. A judge can inspect it. Administrative
private sends also require reliable confidential authenticated channels with
protection of past traffic after retirement. A signature verifier sees only
the public key, message and signature.

A role can be corrupted before or after any atomic activation. Corruption is
classical and permanent for that incarnation. It reveals the entire classical
state, including all earlier inputs, received data, outgoing rows, pending
handles, raw signing tapes, failed trials and reproducible work. No live
signing tapes are erased. Query registers belong to the caller; no copy is
returned on disclosure. At most $t-1$ distinct roles may ever be exposed in
one incarnation, counting its formation and its outgoing transfers. Each
proposed incoming incarnation has its own budget \emph{before} any private
delivery. That budget persists on success. A failed attempt before lock
destroys that incoming incarnation and leaves the outgoing budget unchanged.
After lock the halt rule of \secref{movement} applies.

Honest retired roles erase all private recoverable copies and traffic keys.
Repeated names have isolated states. Returning a previously compromised
device to honest service requires secure recovery. Access to both states
counts in both budgets. The adversary keeps its classical and quantum memory.
The board serializes transfer attempts. A signing session belongs to one
active committee. At the agreed cutover, pending sessions either finish or
are administratively cancelled. All responses already made count. Cancellations by this
agreed rule are outside the fault judgment.

\subsection{Related work and scope}

Changing a sharing and authorizing the new signers are distinct tasks.
Prior work addresses them under different assumptions about the participants
and the verifier. No proof here relies on a result from an unpublished preprint.

\paragraph{Proactive sharing and redistribution.}
Shamir's threshold interpolation~\cite{shamir} underlies our handoff.
Herzberg et al.\ introduced proactive renewal against mobile exposure at
CRYPTO 1995~\cite{renewal}. Frankel et al.\ applied proactive techniques
to RSA in 1997~\cite{frankel}. Desmedt and Jajodia~\cite{redistribution}
studied redistribution to a new access structure without recovering the
secret. Wong, Wang and Wing~\cite{verifiable} addressed verifiable
redistribution between threshold structures. CHURP~\cite{churp} and
Benhamouda et al.~\cite{blockchain} treat dynamic committees and the
long-term protection of shared secrets. Our contribution is not the change
of roster itself. We bind the arithmetic of a change to the signing equation
and account for disclosures across incoming and outgoing roles, including
failed attempts, in the same security experiment.

\paragraph{Rounds and assumptions.}
Boneh et al.\ (BGG+)~\cite{boneh} obtained single-round threshold signing
from LWE via threshold fully homomorphic encryption. Agrawal, Stehl\'e and
Yadav (ASY22)~\cite{asy} reduced the noise flooding in this approach.
Chairattana-Apirom, Tessaro and Zhu~\cite{ctz} support arbitrary
thresholds and a message-independent first round without NIZKs or fully
homomorphic encryption. Liu et al.~\cite{liu} target compact two-round
signatures for small committees under Module-LWE and Module-SIS with static
corruptions in the classical ROM. Our one-round variant requires an agreed
view, and neither mode targets compact signatures.

\paragraph{Proactive signing and identifiable abort.}
\emph{Hermine}~\cite{hermine} is the closest comparison. It already combines
two-round partially non-interactive signing, proactive refresh and
non-interactive identifiable abort (IA), avoiding costly NIZKs. Its
module-lattice assumptions (Module-LWE and Module-SIS) and refresh for a
fixed committee and threshold differ from our use of plain decision LWE and
handoff to a possibly disjoint committee with a new threshold. Our judge
relies on authenticated deadlines, and our signatures grow with the history.
TRaccoon-IA~\cite{ia} adds an interactive procedure on abort, whereas
LaTSEC~\cite{latsec} provides native non-interactive IA with compact
per-party storage. Fadavi, Jao and Jaques~\cite{fjj} combine Shamir sharing
with IA from one-way functions, extending one-time signatures with
multilayer Merkle trees. Here each approval uses fresh one-time point
openings in the spirit of Lamport~\cite{lamport}, authenticated directly by
a reusable local signer rather than by a tree.

\paragraph{Adaptive security and key uniqueness.}
Yan et al.~\cite{yan} give fully adaptive non-interactive threshold signing
in the standard model under pairing-group assumptions. Oriole~\cite{oriole}
tolerates $t-1$ adaptive corruptions in partially non-interactive lattice
signing. Boneh, Chen and Datta~\cite{bcd} obtain adaptive synchronous
lattice signatures with a trusted public-parameter setup. Ciampi, Crites,
Komlo and Maller (CCKM, CRYPTO 2026)~\cite{cckm} give impossibility results
for classes of adaptive-security reductions for \emph{key-unique} threshold
signatures. Our use of a single secret does not give key uniqueness. The
master map $x\mapsto Hx$ is non-injective even with public matrices fixed,
and every binary preimage supports ordinary signing. Appendix~\ref{app:unique}
proves the counting bound and explains the failed hypothesis. The distinction
is algebraic, not a consequence of running the adversary only once.

\paragraph{Quantum chosen-message security.}
Boneh and Zhandry~\cite{bz} studied signatures under superposition signing
queries. Plus-one security counts outputs against queries. Blind
unforgeability, introduced by Alagic, Majenz, Russell and Song
(AMRS)~\cite{amrs}, instead tests forgery on a hidden excluded set.
Chatterjee et al.~\cite{chatterjee} give blind-unforgeable ordinary
signatures in the plain model from LWE with superpolynomial modulus.
Jha et al.~\cite{jha} distinguish counting and exclusion in their splitting
unforgeability definition for authentication. Agarwal, Reimann and
Song~\cite{ars} prove that blind unforgeability implies plus-one
unforgeability in the quantum setting.

Our unit of accounting is an unexposed signer's contribution, not a complete
message--signature pair. Each call fixes its own eligibility circuit before
sampling its coins. For example, two demands can both be eligible only for
the same call, even if two calls were made. A total count alone would miss
the failure. We require an injective matching after accounting for lifetime
disclosures. We claim no equivalence between this experiment and the
ordinary notions just described.

\paragraph{Reference primitive and versions.}
In the terminology of NIST IR 8214C~\cite{nist}, our reference primitive
is the ordinary signer of \secref{movement}, not an existing standardized
signature format. Both signers use the same verifier, which receives a
history inside the signature. The original version~\cite{original} used a
single Shamir key; the subsequent version~\cite{direct} introduced direct
two-round and one-round signing. We retain the two projections and label
reversal, but use freshly blinded representatives, derived quotient targets,
depth-specific offsets and weighted responses to handle mobility and
coherent access at the stated modulus. No earlier security theorem is assumed.

\subsection{What a handoff leaves to prove}

Suppose a verifying history starts at the true genesis but first departs
from the authorized history at a handoff. The outgoing quorum contains a
signer never exposed during that committee's lifetime. Its seal must cover the very child at
which the histories diverge. By contrast, a contribution on an authorized
history may reuse an approval that an honest signer really did issue.
Sections~\ref{sec:params}--\ref{sec:game} specify the protocol and the
experiment that distinguishes these cases.

We need two properties of the same local signature in the same comparison
game. In Sections~\ref{sec:array}--\ref{sec:law}, acceptance at a fresh
label yields a short integer representative or a bounded relation, whereas
issued signatures follow a public law up to a quantified distance.
Section~\ref{sec:comparisons} reaches this game by one relation test followed
by three decision comparisons. Section~\ref{sec:classification} checks the
transfer equations link by link. The public law then lets \secref{estimation}
bound exact guesses. For reused approvals, \secref{counting} accounts for
the capacity of each coherent call by quantum projection.
Section~\ref{sec:decision} combines two relation tests, three comparisons
and an auxiliary row in one decision algorithm. The appendices illustrate
where the arguments would fail under weaker checks.

\section{Parameters and decision assumption}\label{sec:params}

The modulus must accommodate the local signature, the public challenge
computation and the relation tests. We choose the word width against all
three constraints, independently of the number of handoffs.
Write $\ell(b)=\lceil\log_2 b\rceil$, $D_2(b)=2^{\ell(b)}$, $r(b)=\lceil\sqrt
b\rceil$, $l=\ell(n)$ and $d_* = l^2$. For a candidate word width $w\ge8l$ define
\begin{equation}\label{eq:parameters}
\begin{gathered}
 q=2^w,\quad g=nw,\quad a=4n,\quad h=aw=4g,\quad M=(n+1)w,\quad E=n^2,\\
 L=8h,\quad k=32M,\quad u=\ell(16n^2+1),\quad P=Lu,\quad \delta=2^{-g},\\
 B=D_2(8MP),\quad B_J=D_2(128h^2),\quad s=256M r(kP),\\
 T=4g,\quad C_0=T(8nM+E),\quad \Delta=D_2(16ks C_0),\\
 T_o=10(a+1)(P+1)(g+1),\quad X=2B\,2^u,\quad Z=(4n^2+8n+4)X,\\
 U_{\mathrm{rel}}=r(L+10h)\max\{Z,2B_J,2(d_*+2)\}.
\end{gathered}
\end{equation}
The word width is the \emph{least} such $w$ satisfying
\begin{equation}\label{eq:modulus}
q\ \ge\ \max\{4B\Delta,\ 4EM^2T_o,\ 4096nU_{\mathrm{rel}}\}.
\end{equation}
All sizes in \eqref{eq:parameters} are evaluated at that width. We have $g\ge3072$,
$M\le2g$, $k\le P\le g^2$, $d_*\le n$, $u\le3l$. The bound $d_*\le n$ follows
by checking $l=6,7$ and doubling thereafter, and $P\le g^2$ follows from
$32u\le g$. We express exponents in terms of $g$ throughout.

For $w=\Theta(l)$ we have $P=\Theta(gu)$, $s=\Theta(g^2\sqrt u)$, $B=\Theta(g^2u)$
and $C_0=\Theta(ng^2)$. The three terms of \eqref{eq:modulus} have orders
$ng^7u^{3/2}$, $n^3g^4u$ and $n^5g^{5/2}u$ respectively. The last estimate uses
$2^u=\Theta(n^2)$. Thus $w=8l+O(\log l)$ suffices with a large enough constant. The
first term dominates asymptotically, and at the preceding width it still has the
same order and \eqref{eq:modulus} fails. This proves $q=\Theta(n^8 l^{17/2})$ and
polynomial search time. The actual least widths for $n=64,128,256,1024$ are
$142,151,160,177$.

\subsection{Decisional plain learning with errors}

We use the learning with errors (LWE) problem of Regev~\cite{regev} with
the following specific parameters. We make the decision assumption directly
for this distribution; we do not invoke a change of error law.

A decision row has uniform $\alpha\in\mathbb Z_q^n$ and response $\alpha^T v+e$ for
one common uniform $v\in\mathbb Z_q^n$. Each independent $e$ is a sum of $n^2$
independent differences of fair bits, so $|e|\le E$ and $\operatorname{Var}
e=n^2/2$. In the uniform distribution responses are independent uniform residues.
Columns are unconditioned. A genuine matrix has full decision rows as columns. Its
private row $\nu_v=(-v^T,1)$ gives residuals of circular magnitude at most $E$.
Write $g(D)$ for a test's signed probability of one on LWE minus that on uniform.

\subsection{Notation and encoding}

Our default ring for matrices is $\mathbb Z_q$, with centered representatives
in $[-q/2,q/2)$. We write $|b|_q$ for distance to zero on the circle and $\mathcal
I_b=[-b,b)\cap\mathbb Z$. The gadget $G_j=I_j\otimes(1,2,\ldots,2^{w-1})$ satisfies
$G_j[z]=z$ for canonical binary expansion by coordinate, low bit first, columnwise
for matrices. Write $G=G_{n+1}$, $v_\Delta=\Delta e_{n+1}$ and $v_*=(q/2)e_{n+1}$
using the last unit column.

Encodings are injective, with fixed arities or explicit counts. Matrices are
encoded column first, and positions, planes and indices in increasing order.
Residues occupy $w$ bits. An interval element occupies the minimum fixed width
for its offset from the lower endpoint. The encoding of a variable string
$b$ is $1^{|b|}0b$. This convention applies to nonnegative integers in shortest
binary form (one bit for zero) and to the distinct ASCII names of operations.
The key specifies the version and signing mode. Parsers check lengths,
domains, ordering, distinctness, padding, membership and full consumption.
They bound loops by the actual input length before following external counts. A failed request
has a separate failure code. Randomness is independent except for stated
dependencies. There is no retry timing channel.

\subsection{Key and digest}

The dealer draws independent uniform matrices
\[
H:a\times L,\quad J:a\times9h,\quad F:a\times h,\quad W:a\times4h.
\]
It also draws the independent uniform evaluation tables of \secref{evaluation}.
The dealer samples $x\gets\{0,1\}^L$ and sets $U=Hx$. The key $\mathsf{vk}$ contains the
public matrices and tables, $U$, the size pair $(n,N)$, a versioned profile,
signing mode, initial roster and threshold. Here $n$ determines the dimensions;
the separate roster bound $N$ fixes the field $\mathbb F_p$ as below. The
profile specifies the encoding version and one common circuit compilation,
including gate order, for \eqref{eq:packet}. Only $U$ depends on $x$. The
ordinary secret is $x$.

For an encoded string $b$, the digest algorithm prepends to $b\,1\,0^{|b|}$
just enough zeros to bring the length to a multiple of $h$. Starting
at $0^h$, it updates its state on each block $b'$ by
\[
\sigma\gets [H(\sigma\Vert b'\Vert0^{L-2h})].
\]
We denote the resulting digest by $\mathcal H$. The trailing zero count determines the
input length and thus the padded length, giving a suffix-free encoding. Equal
digests of distinct inputs yield a nonzero binary difference in the kernel of $H$
by tracing the last updates backwards to the first unequal input pair. If no pair
differed, the shorter stream would be a suffix.

\section{Sharing and transferring the master secret}\label{sec:movement}

The public key fixes an image of the secret. What changes at a handoff is
the polynomial that shares it and the evidence each recipient can present
for its new share. We first distinguish a field value from the integer
vector used to sign for its image.

\subsection{Field interpolation and private openings}

Let $p$ be the least prime above $\max(2,N)$, found by trial division. Then $p$ is
odd and $p\le2n$ by Bertrand's postulate. Positions $1,\ldots,m$ lie in $\mathbb
F_p$, with ordinary representatives in $[0,p-1]$ denoted by a bar. For a quorum $O$
of size $t$ write
\[
a_i^O=\overline{\prod_{j\in O\smallsetminus\{i\}}\frac{-j}{i-j}},
\qquad m_{jb}=\overline{j^b}.
\]
The basis polynomials giving these weights interpolate at all $t$ points by the
degree root bound. For a polynomial of degree below $t$ the weighted sum of
evaluations gives its constant modulo $p$. Given any constant, the evaluations at
any $b<t$ distinct nonzero points are independent uniform for independent uniform
coefficients of positive degree. The first $b$ positive powers form a Vandermonde
matrix times an invertible diagonal. Every affine fiber has the same size.
These facts apply coordinatewise to vectors of length $L$.

A field draw takes up to $16g$ independent $\ell(p)$-bit trials. It stops at
the first value below $p$ and returns that value, or zero on exhaustion. A live
role stores every trial actually drawn. The distance per draw from exact sampling
is at most $2^{-16g}$ by coupling. This affects no algebraic identity. Exact
independent field sampling can also be used with expected polynomial time. For the
latter convention one can couple the real run to the capped run at an extra cost of
the same size in \secref{decision}.

For a field vector $y$ and an independent draw $r\in\{0,1\}^L$, the opening and
its public image are
\begin{equation}\label{eq:opening}
v(y,r)=\bar y+pr\in[0,2p)^L,\qquad C(y,r)=H v(y,r).
\end{equation}
The integer vector and the pair describe the same private opening. Its recipient
checks both the interval and the image. Only $y$ is a Shamir evaluation;
interpolation never involves the blinding coins. The local algorithm
$\mathsf{Sign}(R,Y,v)$ of \secref{local} signs a record $R$ with $Hv=Y$,
$\|v\|_\infty\le16n^2$. Every record includes $\mathsf{vk}$, its operation name,
exact indicated structural context, position or index where applicable, and the
target $Y$. Structural contexts exclude signature bytes.

\subsection{Genesis}

The dealer samples $f$ of degree below $t$ with $f(0)=x$ and independent
coefficients of positive degree, then sends each role its separately blinded opening
$v_i=v(f(i),r_i)$ privately. The structural genesis $\mathcal P_0$ contains the
prescribed roster, threshold and all $C_i=Hv_i$. The dealer signs the
\textsf{genesis} record on $\mathcal P_0$ under target $U$ using $x$, publishes the
structure and signature, and retires. An ordinary signer with only $x$
and the public key generates this same genesis, keeps all openings and executes
\secref{signing} locally for any initial quorum. An ordinary oracle may cache one
genesis. The verifier receives the file inside the signature and checks it from the
key.

\subsection{Five phases of a handoff}

An agreed header $A$ contains the complete active structural history $\mathcal P$,
a fresh increasing attempt number at that parent, an outgoing $t$-subset $O$, and
the proposed ordered distinct roster and threshold $1\le t'\le m'\le N$. Reuse of
the roster and threshold gives refresh. Completely disjoint rosters are allowed.
Every phase closes before the next. All public signature checks use \secref{local}.
The notation $p^{-1}$ \emph{on images} means inverse modulo $q$, which exists
because $p$ is odd.

\begin{enumerate}
\item \textbf{Rows.} Each old $i\in O$ draws a polynomial
\[
f_i(D)=a_i^O y_i+\sum_{b=1}^{t'-1} w_{ib}D^b
         \quad\text{over }\mathbb F_p
\]
with new independent coefficients of positive degree. The sender makes independently blinded
openings $v_{ib}^{w}$ of $w_{ib}$ and $v_{ij}^d$ of $d_{ij}=f_i(j)$ for each
incoming position $j$. Write $Z_{ib}=Hv_{ib}^{w}$ and $D_{ij}=Hv_{ij}^d$. The
public row $R_i$ consists of these images. For each cell define
\begin{equation}\label{eq:row}
\begin{aligned}
    z_{ij}&=\Bigl(a_i^O v_i+\sum_{b>0}m_{jb}v_{ib}^w-v_{ij}^d\Bigr)/p
          &&\text{over the integers},\\
    Y_{ij}&=p^{-1}\Bigl(a_i^O C_i+\sum_{b>0}m_{jb} Z_{ib}-D_{ij}\Bigr)
          &&\text{modulo }q.
\end{aligned}
\end{equation}
The field equation makes the numerator divisible by the field prime, and
$Hz_{ij}=Y_{ij}$. The sender signs once under each
$Z_{ib},D_{ij},Y_{ij}$ with its indicated representative and distinct role
\textsf{coefficient}, \textsf{cell}, \textsf{row quotient}. Each record binds
$A,i,R_i$ and the specific index. In one activation the sender posts the row
and all these signatures and sends the cell openings privately to their
recipients. Every attempt uses fresh coins.

\item \textbf{Complaints.} Each incoming $j$ posts a bit vector marking exactly
the missing or invalid private openings, indexed by $O$. The public checks at this
phase concern shape and presence.

\item \textbf{Repairs.} Each marked sender publicly posts precisely the requested
valid openings. The interval and image checks are unchanged. A marked cell uses that
replacement. A private failure cured this way ends the dispute. An accusation alone
never convicts.

\item \textbf{Sums and lock.} Each incoming $j$ uses all checked openings $\tilde
v_{ij}$, sums their reductions modulo $p$ to $y'_j$, and makes an independently
blinded $v'_j=v(y'_j,r'_j)$, $C'_j=Hv'_j$. Define
\begin{equation}\label{eq:sum}
z'_j=(\sum_{i\in O}\tilde v_{ij}-v'_j)/p,\qquad
Y'_j=p^{-1}(\sum_{i\in O}D_{ij}-C'_j).
\end{equation}
The recipient signs under $C'_j$ and $Y'_j$ using $v'_j$ and $z'_j$, with roles
\textsf{head} and \textsf{sum quotient}, binding $A,(R_i)_{i\in O},j,C'_j$, then
posts the image and signatures. Passing all checks locks the exact structural child $\mathcal P'$
consisting of $\mathcal P$ extended by the new header fields, rows and vector of
new images. At this point it becomes authorized irrevocably, including on
subsequent seal failure. The parent signing service closes at lock and no signing
service runs during sealing.

\item \textbf{Seals.} Each $i\in O$ signs the \textsf{seal} record on the full
$\mathcal P',i$ under the old $C_i$ using $v_i$. No signing query can request this
role. All $t$ seals are required. On success the old roles retire and the new
ones become active with their openings, retained histories and common file. A failure after
lock leads to fault identification and a halt, with no retry, rollback or
child signing service. The exposure sets freeze at a terminal halt.
\end{enumerate}

Failure before lock retires the incoming roles. A retry starts a new incarnation
with fresh rows, even on identical proposals. The old roles keep all failed-attempt
data while live. No other child can reach sealing at a locked parent. This
convention accounts for an adversary withholding its last seal after receiving
honest authorizations.

\subsection{Offline history verification and correctness}

A file contains exactly one genesis signature and the row, sum and seal signatures
for every claimed link. A structural history stores each extension once. The
verifier rebuilds each full prefix and checks the rosters, thresholds, positive
attempt numbers (failed attempts may be skipped), exact old positions and
dimensions, and all required targets and signatures. It computes the quotient
targets itself. A complaint transcript, an alternate version of a record or
a missing signature invalidates the file. There is no recency test: old
signatures remain valid.

The absolute coordinate bound in \eqref{eq:row} is at most $2t'p+2$, and in
\eqref{eq:sum} at most $2(t+1)$ even on arbitrary accepted private openings. Both
are at most $16n^2$. Thus honest local signing is always defined. For an honest
transfer the new polynomial is $\sum_{i\in O} f_i$, of degree below $t'$ and
constant $x$ by interpolation. One independent uniform vector of nonconstant
coefficients suffices for uniform refresh given the others. With the capped sampler
the distance is at most $t(t'-1)L2^{-16g}$ for this draw by coupling, also
conditional on a fixed past and proposal. No uniformity conditional on an
adversarial completion choice is asserted. The handoff needs no separate
reconstruction of $x$. At $t=1$ the sole outgoing signer already holds $x$
as its field value and has weight one. At $t'=1$ the new polynomial is
constant, so every recipient holds $x$ as its field value. A threshold-one
incarnation permits no exposures. Any $t$ consistent evaluations recover $x$.

\section{Signing, coherent access and identifiable abort}\label{sec:signing}

Once the handoff succeeds, the new signers can use their head openings
without consulting their predecessors. A contribution has two parts:
an approval that depends on the width of the view and a selection of
points that depends on its contents. This distinction matters when the
view itself is in superposition.

\subsection{The signing board}

A session has the active history $\mathcal P$ and file, a unique agreed name,
and an ordered subset $S$ of exactly $t$ positions. A larger willing set
chooses a quorum. In two-round mode the board receives two sets of posts.

\begin{enumerate}
\item Each $i\in S$ posts an independent $g$-bit nonce and remembers its pending
send. A failed slot ends the session.
\item The parties now need the agreed message, which may arrive after round one. Each $i$
checks the common view, pending handle and its own nonce, answers once by the rule
below and closes the handle. The view string $v$ encodes the session name, $S$, all
nonces in order and the message.
\end{enumerate}

In \emph{one-round mode} the parties agree on the session name, set and message
before signing. The signature omits the first posts and nonce list. The view
contains $t$ zero words in place of the nonces; the oracle rejects a view
with any nonzero nonce. There is one deadline and no first-round tape.
Every record binds the fixed mode. Both algorithms use fresh local randomness.

\subsection{Preparing a contribution}

At position $i$ a single preparation for width $b=|v|$ suffices for all views
of that width within a call. For each $j=1,\ldots,b+h$ and $c=0,1$ the signer
independently draws a point and computes its image:
\[
X_{jc}\gets\{0,1\}^{b+4h},\qquad V_{jc}=\mathcal H(\mathsf{point},b,X_{jc}).
\]
The private bank stores the points $X_{jc}$; $V$ is its public image array.
The signer produces a local signature $\sigma$ on
\textsf{approve} with context $(\mathcal P,i,b,V)$ under $C_i$ using $v_i$. This
signing computation reads the bank through $V$ alone. The contribution is
\begin{equation}\label{eq:answer}
\omega=(V,\sigma,(X_{j,z_j})_{j=1}^{b+h}),\qquad
z=v\Vert\mathcal H(\mathsf{body},\sigma).
\end{equation}
Only the selection depends on the particular $v$ of this width. The combiner
checks $i\in S$, view syntax, all sizes, the local signature on the reconstructed
record and all selected digests. It then concatenates the structural history,
file, session name, set, transmitted nonces if any and ordered contributions.
Given only $\mathsf{vk},m_{\mathrm{msg}},\Sigma$, the verifier checks the entire
file, reconstructs $v$ including the supplied message and verifies all $t$
contributions. Bank points, local signing coins and rejected attempts stay in the
live role.

\subsection{Coherent share oracle}

A call at the active history specifies classical width $b$ backed by the caller's
registers and a classical polynomial eligibility circuit $E_c(i,v)$ fixed before
the fresh coins. The oracle makes an independent preparation for \eqref{eq:answer}
at \emph{every} currently honest position for that width, even if the position
has no eligible address. Eligibility is the intersection of the circuit test
with honest membership, valid syntax, the mode constraint and $i\in S$.
On any input, including one entangled with a reference, the oracle implements
\begin{equation}\label{eq:oracle}
|i,v,z'\rangle \longmapsto
|i,v,z'\oplus R_{\mathcal P,b,E_c}(i,v)\rangle.
\end{equation}
The response is \eqref{eq:answer} at eligible addresses and a fixed failure
answer elsewhere, with a success bit and canonical zero padding. Each Boolean
gate can write its output by controlled XOR while preserving its inputs.
The circuit computes the response, XORs it into the answer register and
reverses all work. It measures neither the address nor the validity bit nor
the answer. The oracle records the classical preparations, widths, history
and eligibility. Its state update is independent of the address, and all
branches at one position in a call share the same preparation.

For a \emph{fixed tape}, the XOR map \eqref{eq:oracle} is self-inverse. Every new
invocation, including one requested in the inverse direction, is charged as a
separate call and draws a fresh independent preparation. It is not in general the
inverse of a previous randomized invocation. The caller has no further access to
the old preparation except by charged disclosure.

Real board contributions count as singleton-eligible basis calls preparing just
their sender. All other positions are ineligible there. A response counts even if
suppressed or the session later aborts. The oracle allows arbitrary syntactically
legal views without pending handles. First sends are independent public randomness.
Even a coherent nonce lookup with fresh per-position coins can be implemented
locally by the same reversible method. Neither mode needs an oracle for a random
function.

\subsection{Identifiable abort}

At the first failed phase the judge outputs the first failed required position in
canonical order, the phase and the authenticated slot with its failed public check
or authenticated absence. Traffic outside the prescribed slots does not count. Valid board
inputs and reliable delivery to honest endpoints are part of the interface.

By \secref{local} every honest post under a valid opening passes on every tape.
Each honest sender can repair any complaint, and each honest receiver can always
post its complaint vector. After satisfactory repairs every honest receiver has
checked openings for all its cells, sufficient to compute \eqref{eq:sum} and sign,
even for adversarially chosen rows. It follows by induction from genesis that
every honest active role has an opening of its head image. This needs no uniqueness or
extraction. If all public checks pass, the canonical file or combined signature
passes those same checks. Otherwise the selected endpoint deviated at its required
activation. Later corruption cannot change that fact. Thus the probability of
failing to obtain a result or a named culprit, or of blaming an honest activation,
is zero under these interfaces. A completed transfer with inconsistent private
values is addressed by the security game separately.

\section{The joint security game}\label{sec:game}

The judge can identify a failed slot without establishing that every accepted
row is consistent with the other rows. We test witnessed inconsistency
together with unauthorized handoffs, recovery and excess contributions.

The adversary receives the key, genesis structure and file. The game allows
arbitrary polynomial interleavings of the board, preparations and calls,
rushing, classical corruption and administrative proposals subject to
Sections~\ref{sec:result}--\ref{sec:signing}. The adversary controls corrupted
roles. The game maintains the authorized structural prefixes from genesis through
every lock, each with its lifetime exposure set $I_{\mathcal P}$. A role honest at
formation means a dealer-generated initial position or a receiver honest at its
atomic head post. The game keeps private audit copies for the final test,
inaccessible through retirement.

The adversary returns a classical list of typed entries. The game parses and
checks each claimed object. A bare evaluation entry names one position and supplies one field
vector, checked privately by the game. Entries can repeat. Invalid entries gain no
credit. The event $\mathsf{Bad}$ is the union of the following wins.

\begin{enumerate}
\item A verifying full signature uses an unauthorized structural history. Changing
file signatures alone does not change a history.
\item At authorized histories every valid full signature and every valid
standalone contribution with its view gives a demand $(\mathcal P,i,v,\omega)$
for each required position outside $I_{\mathcal P}$. Exact duplicates count
once, but distinct valid bytes at the same view count separately. A demand
is adjacent to each call at its history and width that prepared its position
and allowed its address. The adversary wins if there is no injection of
demands into adjacent calls. An entire coherent call has capacity one.
The game repeatedly searches for an augmenting path and augments along it. If a larger
matching exists, the symmetric difference contains an augmenting path, so this
check is polynomial.
\item A binary preimage of $U$, a correct guess of the \emph{bare field evaluation}
at a named authorized never-exposed position, or an integer representative of norm
$\|\cdot\|_\infty\le X$ of an authorized head $C_i$ at a never-exposed position.
Also count a different such representative at any honestly formed head when
compared with its actual vector, even after exposure.
\item At each authorized history the game collects the field values of all
honestly formed openings and all valid supplied head openings of
\eqref{eq:opening} for that history. The adversary wins if these do not lie
on one polynomial of degree below the threshold with constant the actual
$x$. The test includes inconsistent duplicates and also applies to honest
values alone. It uses linear elimination over $\mathbb F_p$.
\end{enumerate}

The matching rule gives the below-threshold guarantee for singleton calls. If the
union of exposures and approvals on a message has size below $t$, a claimed quorum
on that message has an unmatched demand. The rule also protects exact views and
excludes any efficiently specified set before a coherent call. It counts
contributions. Alterations solely to file bytes or corrupt contributions do not add
honest demands. The honest board on a fixed quorum with no exposures simulates
each signature of the ordinary cached-genesis signing oracle. A new message
either uses an unauthorized history or lacks eligible calls for its contributions.
This proves the ordinary corollary with the same coefficient.

\paragraph{Finite budget.}
Let $1\le Q\le2^{d_*}$ be a public polynomial upper bound on each of the following
counts individually: honest local signatures (including all preparations and
administrative signatures), honest blinded images, individual field draws, local
records inspected in locked posts and verified final objects (counting all
occurrences), attempted transfers and final entries. Separately, the call count and
the maximum numerical view width satisfy
\[
  \#\{\text{calls}\}\le Q,\qquad \max_{\mathrm{calls}} b \le Q.
\]
The maximum is zero in the absence of calls. The width condition does not
bound the domain size $2^b$ by $Q$. The clock bounds are worst-case bounds
valid on every comparison tape. A larger bound only increases the resources. Other bit lengths and
computation have polynomial clocks. No clock or number of epochs enters the key.
The finite range holds eventually for any fixed polynomial schedule.

\section{Labels and the private simultaneous array}\label{sec:array}

One call can prepare approvals at many positions even though it counts only
once. In the proof we can list the records for which honest parties prepare
signatures without listing the addresses in a query. We associate a label
with each such preparation and arrange for the whole list of labels to
admit a common digest in a private system of equations.

For a record $R$, the signer draws $\rho$ uniformly in $\mathcal I_{B_J}^{9h}$. The verifier
derives the label
\begin{equation}\label{eq:label}
\lambda_R=J\rho+F\mathcal H(R).
\end{equation}
If distinct records have the same label, equal digests give the trace of
\secref{params}. Unequal digests give the nonzero relation $(\rho-\rho',\mathcal
H(R)-\mathcal H(R'))$ on $[J\mid F]$.

\subsection{A private system of simultaneous equations}

We define a fixed Boolean computation used inside \secref{evaluation}. Its input
comprises $W$, a label $\lambda'$, a dimension $2\le d\le d_*$ on $\ell(d_*+1)$
bits, a vector $C_*\in\mathbb Z_q^a$ and a packet $\pi$. The packet has $d_*$
address bits and $d_*$ slots of $4h$ integers each, in $[-d_*-2,d_*+2]$ using
$\ell(2d_*+5)$ bits per integer. Only the first $d$ address bits and slots
are active. All unused \emph{bits} must be zero, and unused codes are invalid.

For an address $x'\in\{0,1\}^d$ put $p_x=1+\sum x'_b$, $S_0=\{1,\dots,d\}$,
$S_d=\varnothing$ and
\[
S_j=\{1,\ldots,d-j-1\}\cup\{d-j+1\}\quad(0<j<d),
\qquad T_j=S_{j-1}\smallsetminus S_j\quad(1\le j\le d).
\]
Restrictions follow increasing bit order, low bit first. For $j<d$, $L_j(x')u_j$
applies $G_a$ to block $x'|T_j$ in the four blocks of $h$ entries in slot $u_j$,
numbered from zero. Here $|T_j|\le2$. At $d$, use blocks $(b,c)$ in binary order
with $c$ fastest and $b=x'|T_d$ a single bit. Put
$L_d(x')u_d=G_a(u_{d,b,0}+p_xu_{d,b,1})$. The packet must satisfy
\begin{equation}\label{eq:packet}
L_1(x')u_1=\lambda',\quad
L_j(x')u_j=Wu_{j-1}\ (2\le j\le d),\quad Wu_d=C_* .
\end{equation}
Two solutions for different labels at the same address, dimension and digest
must differ in some slot. At the last such slot, the next equation or the final equation gives
$W(u_j-u'_j)=0$ with nonzero difference bounded entrywise by $2(d_*+2)$.

\paragraph{Simultaneous filling.}
For the private array we need a last slot common to all addresses.
For any list of $2^d$ labels indexed by address, we start with
$f_0(x')=\lambda_{x'}$. At each $1\le j<d$ we will have
$f_j(x')=F_{j,r,0}+p_xF_{j,r,1}$ for row $r=x'|S_j$. A row $r$ and block
$\alpha=x'|T_j$ specify all indices of $S_{j-1}$. At step one the two source
vectors are $E_{r,\alpha,0}=(1-p_x)\lambda_{x'}$, $E_{r,\alpha,1}=\lambda_{x'}$.
At later steps they are the two previous $F$ vectors at the specified old row.
Unused blocks are zero. For each block and $c=0,1$ we form suffix sums in
residues and digit differences over the integers,
\[
D_{r,\alpha,c}=\sum_{s'\ge r} E_{s',\alpha,c},\qquad
b_{r,\alpha,c}=[D_{r,\alpha,c}]-[D_{r+1,\alpha,c}]
\]
with zero empty suffix. Block $\alpha$ of $u_j(x')$ is
$b_{r,\alpha,0}+p_x b_{r,\alpha,1}$. Its entries have magnitude at most $d+2$. The
selected block maps to $f_{j-1}(x')$ since $G_a b_{r,\alpha,c}=E_{r,\alpha,c}$.
Applying $W$ to the four concatenated blocks of differences separately for $c=0,1$
gives $F_{j,r,c}$ and $Wu_j=f_j$. Finally $T_d=S_{d-1}$, so concatenating
$[F_{d-1,b,c}]$ gives one common last slot $u_d$ and digest $C_*=Wu_d$. This works at
$d=2$ as well. The work is $2^d\operatorname{poly}(n)$. The sets may drop and
reintroduce indices. There are no parent or sibling authentications.

\subsection{Local predicates for the private test}

The syntax checks and \eqref{eq:packet} admit a uniform Boolean circuit
in which each gate has at most two inputs. We fix one branch for each possible
$d$, gate it by equality to the input dimension and OR the outputs. Each branch checks
padding and integer codes, sums address bits, selects blocks with bit multiplexers
and computes the displayed products and row sums modulo $q$. The circuit uses
low-to-high ripple addition with carry, subtraction by complement and one,
low-word shift and add for products, and scans in index order. It represents
signed entries modulo $q$ after checking their codes. Boolean formulas use
AND, OR, XOR and NOT with sequential folds. Any one fixed such compilation within the bounds below works and must be
common to all algorithms. The wires never depend on a signing witness.

Tag positions correspond first to the packet bits, then to the gate outputs,
one position apiece.
External inputs are $W,\lambda',d,C_*$. Let $b_\tau$ count tag positions and $J_c$
count the predicates consisting of gate consistency at each gate and final output
one. Each predicate uses at most three bits from tagged positions or external
inputs, with repetitions permitted. Thus all predicates holding implies a valid
packet by gate induction. We may use $b_\tau,J_c\le g^{12}$. For example the packet
has fewer than $g^4$ bits, and per branch there are at most $100(d_*+1)(a+1)(4h+1)$
word products, additions and selections for \eqref{eq:packet}. Each costs at most
$1000(w+1)^2$ gates by the scans above. Even allowing $1000g^4(w+1)^2$ additional
gates per branch for syntax, counting and controls gives the stated bound for
$g\ge3072$, $d_*\le g$, $w\le g$. Only the reduction ever computes a packet and its
consistent gate outputs.

\section{Public evaluation with depth-specific offsets}\label{sec:evaluation}

Real signers never fill the private array. Instead, the public computation
associates one matrix with each local predicate, starting from a raw uniform
tag
\[
\tau=(A_\tau,b)\in\mathbb Z_q^{b_\tau\times n}\times\mathbb Z_q^{b_\tau}.
\]
A \emph{hypothetical} input $\xi$ has $i_*=g+\ell(d_*+1)+h$ bits encoding
$(\theta,d,C_*)$, where $\theta\in\mathbb Z_q^n$. A tagged bit reads as one on
$[q/4,3q/4)$ modulo $q$ for the corresponding entry of $b-A_\tau\theta$. For each
local predicate separately form a branching program with $W,\lambda_R,\tau$ public.
The program decodes at most three bits. It reads a direct external hidden bit
once, or scans all $g$ bits of $\theta$ per tagged position with a running
residue. The predicate returns a bit $f$. A path reads at most $T=4g$ hidden bits.

A branching program here is an acyclic directed graph of hidden-bit reads with two
outgoing edges and terminals. For this scan and the outer scan below, we fix
the public inputs and unroll by time, configuration and read count, shortcutting
deterministic computation to the next read. Each scan retains only a constant
number of residues, bits, indices and loop counters, recomputing when specified.
The space is logarithmic in $n$ and time polynomial, giving polynomially many
nodes. We merge equal configurations at equal time and read depth. The depth
of a node is one plus the number of preceding hidden reads. In particular no
child uses its parent's depth. The graph is fixed before the evaluation tables
come into play; no simplification may depend on their values.

The real key includes the following independent uniform matrices, all of height
$n+1$.

\begin{center}
\small
\begin{tabular}{@{}llc@{}}
\toprule
Matrix & Indices & Width \\
\midrule
$B_i$ & $1\le i\le i_*$ & $M$ \\
$P_r$ & $1\le r\le T$ & $k$ \\
$Q_{ri}$ & all depth and bit pairs & $k$ \\
$T_*$ & one & $k$ \\
$E_l$ & $1\le l\le g$ & $M$ \\
\bottomrule
\end{tabular}
\end{center}

For each predicate the terminal matrices are $0,T_*$ for output zero and one.
The evaluator visits each node once in reverse order. For children $U_0,U_1$
at a read of bit $i$ at depth $r$ it computes
\begin{equation}\label{eq:root}
U_{\mathrm{node}}=U_0+B_i[U_1-U_0+P_r]-Q_{ri}.
\end{equation}
We write $D$ for the root of that predicate. All predicates and tags share
the full table family. The offsets $P_r$ are public. The evaluator needs no hidden bit.

\subsection{Comparison keys and two properties of the root}

The proof needs two different facts about a root. A failed predicate must
give a residual bound even for a malicious input. For a satisfied predicate
we need uniformity only at a fixed independent input. The terminal comparison
alone uses the following joint choice of tables:
\begin{equation}\label{eq:tables}
B_i=B_i^0+\xi_i G,\qquad Q_{ri}=Q_{ri}^0+\xi_iP_r,\qquad
E_l=E_l^0+[s_A]_lG.
\end{equation}
All $B_i^0,Q_{ri}^0$ are jointly genuine under one $s_A$, and all $E_l^0$ jointly
genuine under an independent $s_E$. The $P_r,T_*$ stay independent uniform.
Substitution in \eqref{eq:root} gives the selected child plus
\begin{equation}\label{eq:residual}
B_i^0[U_1-U_0+P_r]-Q_{ri}^0 .
\end{equation}
Consequently the following hold.

\begin{itemize}
\item \textbf{Failed predicate.} Except for an event of probability $\gamma\le
i_*2^M e^{-64M}$, every $\nu_{s_A}B_i^0$ has an integer error row of $\ell_1$ norm
at most $8nM$. Indeed one error has moment generating function
$\cosh(z/2)^{2n^2}\le e^{n^2 z^2/4}$ by the power series. The estimate follows
from exponential Markov for each signed row sum at threshold $8nM$, optimized
in $z$ and summed over $2^M$ sign patterns and all rows. Every $Q_{ri}^0$ error is bounded by $E$ on every tape. Following
the selected path, on the complementary event every column of any root with $f=0$
has residual at most $C_0$ under $\nu_{s_A}$. This is simultaneous even for
malicious inputs.
\item \textbf{Satisfied predicate at a fixed independent input.} Fix the program,
its hidden bits and all base matrices $B_i^0,Q_{ri}^0$, independently of $P_r,T_*$.
If $f=1$, then $D$ is a uniform matrix over the remaining setup coins. We follow
the selected path from greatest to least depth. At depth $r$ the child
difference is fixed conditional on $T_*$ and all deeper pads. The fresh $P_r$ makes
$U_1-U_0+P_r$ uniform independent of those data. Thus the digit matrices in
\eqref{eq:residual} on this path are jointly independent of $T_*$. There is only
one selected node per depth. The root is $T_*$ plus a sum independent of $T_*$. No
joint uniformity of several roots is necessary.
\end{itemize}

The second conclusion applies to the entire \emph{presampled} list in
\secref{comparisons} one marginal at a time. It would be incorrect to assert
uniformity conditional on an adversarially chosen tag. For the real setup at a
fixed independent input the root is also uniform. If a read occurs, the root
subtracts its independent $Q_{ri}$, unused below it. One can ensure a read even for
a predicate with only public inputs by a dummy read of the first hidden bit with
identical successor, as we stipulate here. This fits $T$. This last fact is used
only for the separate real privacy statement.

\section{The direct local signature}\label{sec:local}

The same local signature must handle a binary master, a blinded opening
and a possibly negative quotient. Signed digit planes let us treat them
all with the matrix
\[
H^\#=[H\mid2H\mid\cdots\mid2^{u-1}H].
\]
For a signed representative $y$ let $y^\#$ consist of the binary digits of each
magnitude with that coordinate's sign, ordered by planes. It is in $\{-1,0,1\}^P$
and $H^\# y^\#=Hy=Y$. Write $\mathrm{fold}(z)=\sum_{i=0}^{u-1}2^i z^{(i)}$ for any
integer planes. The verifier does not require an extracted representative to be
binary or in a canonical field interval.

\subsection{Challenge computation}

For each $j=1,\ldots,M$ the public arguments are a column $l_j$ of height $a$ and a
matrix $K_j$ of size $(n+1)\times P$. The following scan has a hypothetical $g$-bit
input $s_A$. For each column $K_{j,i}$ read the centered representative modulo
$q/\Delta$ of
\[
\left\lfloor \frac{(\nu_{s_A}K_{j,i}\bmod q)+\Delta/2}{\Delta}\right\rfloor.
\]
The numerator uses the unsigned residue. For the resulting integer vector
$\tilde r_j$, the scan outputs $p_j=0$ exactly when
\begin{equation}\label{eq:prediction}
\tilde r_j\in\mathcal I_{B-1}^P,\qquad H^\#\tilde r_j=l_j.
\end{equation}
Otherwise it outputs one. It scans the ranges first, then recomputes the coordinates
in order for each row product. This takes at most $T_o$ hidden reads and logarithmic
space.

At bit $l$ the public evaluation combines child columns $u_0,u_1$ by
$u_0+E_l[u_1-u_0]$, with terminal columns zero and $G_{:,j}$, column $j$ of $G$,
for outputs zero and one. The roots $V_j$ of these scans determine the challenge:
\begin{equation}\label{eq:challenge}
\mathcal C((l_j,K_j)_j)=[v_*+\sum_j V_j].
\end{equation}
In \eqref{eq:tables}, the selected-child calculation gives
\[
\left|\nu_{s_E}\left(\sum_j V_j-G(p_j)_j\right)\right|_q
         \le EM^2T_o<q/2 .
\]
The challenge cannot equal the predictions at all positions. Otherwise the
difference inside parentheses would be $-v_*$, whose private projection has
magnitude $q/2$.

\subsection{Signing and checking}

For a local record $R$, target $Y$ and representative $y$ with $Hy=Y$ and
$\|y\|_\infty\le16n^2$, the procedure below defines $\mathsf{Sign}(R,Y,y)$.
Its verification algorithm takes only $R,Y$, the public key and the local
signature.

The signer draws one pair $\rho,\tau$ as in Sections~\ref{sec:array}--\ref{sec:evaluation}
and computes all the roots $D$ with the same label and tag. For \emph{each}
predicate the signer then generates a part independently, using that
predicate's root and a uniform binary $k\times P$ matrix $R_y$ to form
\begin{equation}\label{eq:commitment}
C=D R_y+v_\Delta (y^\#)^T.
\end{equation}
This $C$ stays fixed for up to $256g$ independent trials. The one-dimensional
mass function is
\[
w_s(t)=2^{-2s^2}\binom{2s^2}{s^2+t}
\]
with value zero outside its support. A draw uses $2s^2$ fair bits and subtracts
$s^2$ from their sum. Write $w_s(S)$ for the product over an array.

\begin{enumerate}
\item For each $j$ the signer draws $r_j$ uniformly in $\mathcal I_B^P$ and $S_j\in\mathbb
Z^{k\times P}$ independently according to $w_s$. It computes $l_j=H^\#r_j$, $K_j=D
S_j+v_\Delta r_j^T$, and $c=\mathcal C((l_j,K_j)_j)$.
\item The integer responses are $z_j=r_j+c_j y^\#$ and $b_j=S_j+c_j R_y$.
Acceptance requires $z_j\in\mathcal I_{B-1}^P$ and every column of $b_j$
to have $\ell_1$ norm at most $4ks$. If both checks pass, the signer rounds
the following probability \emph{down} to a multiple of $2^{-64g}$ and uses
$64g$ fair bits to accept with that rounded probability:
\begin{equation}\label{eq:weight}
\min\{1,w_s((b_j)_j)/(2w_s((S_j)_j))\}.
\end{equation}
The signer stops at the first success. Binomial coefficients and products have
polynomial bit length, so the floor uses integer arithmetic. On exhaustion the
signer repeats the computation with zero nonces $r_j,S_j$ and returns directly.
This fallback is always in range
since $B>2$ and $R_y$ is binary.
\end{enumerate}

The signature contains only $\rho,\tau$ and, in predicate order, the tuples
$(C,c,(z_j,b_j)_j)$. The encoding places each $b_j$ entry in $[-4ks,4ks]$
and enforces the column bounds. All raw
signer data are retained, including the trials and threshold coins. One may use a
fixed tape with independent unused suffix. The coins for obtaining $\rho,\tau$ in
comparison games are always just their raw bit strings from the role's perspective.

The verifier checks all formats and response bounds, recomputes the roots, and for
every predicate requires the same equation
\begin{equation}\label{eq:check}
 c=\mathcal C\left(
      (H^\# z_j-c_jY,\ D b_j+v_\Delta z_j^T-c_j C)_{j=1}^{M}
                  \right).
\end{equation}
Substitution cancels both terms involving the key and the seed. Thus every honest
trial returned, including fallback, passes for every key tape. This proves the
local correctness used for attribution.

\paragraph{Extraction at a failed predicate.}
To recover a representative we need a prediction error in a specific
direction. Under \eqref{eq:tables} and the simultaneous good error bound of
\secref{evaluation}, if $f=0$, any challenge-zero position of a verifying tuple has
second argument $D b_j+v_\Delta z_j^T$. The projected error is at most $4ks
C_0<\Delta/2$. By $2B<q/\Delta$ the centered reading is exactly $z_j$. Its first
argument is $H^\# z_j$. Thus $p_j=0$. By \eqref{eq:challenge} the first
disagreement has $c_j=1,p_j=0$. Equation \eqref{eq:prediction} there gives
\begin{equation}\label{eq:extraction}
\widehat y=\mathrm{fold}(z_j-\tilde r_j),\qquad
H\widehat y=Y,\qquad \|\widehat y\|_\infty\le X.
\end{equation}
This argument makes no assumption that $C$ was honestly formed. The first
failed predicate suffices for extraction and is the one we use. If none fails,
every decoded gate check passes and the decoded packet
satisfies \eqref{eq:packet}. The calculation is simultaneous for all accepted
records at this endpoint.

\section{Why issued responses hide their representatives}\label{sec:law}

Extraction at a failed predicate gives a representative. An issued record poses the opposite
problem: even if the signer is later exposed, we need to account for how
much its response revealed before disclosure.

We use total variation for finite classical data. Coupling their common mass first
bounds every eventual event gap, also when agreement causes the same quantum
channel on registers and reference. Conditional tape kernels contract this
distance. One may sum costs through the first disagreement, or fix the setup, sum a
uniform history bound and average over the \emph{initial} setup law.

For uniform residue matrices $A$ with $b$ output bits and $d$ columns let
$\epsilon(A)$ be the distance of $A$ times a uniform binary column from uniform,
for that fixed $A$. Then
\begin{equation}\label{eq:distance}
\mathbb E\epsilon(A)\le \mathcal L(b,d)
          =\tfrac12 2^{(b-d)/2}.
\end{equation}
For two distinct binary inputs, at least one coordinate of the difference is
a unit. Their images therefore collide with probability $2^{-b}$. Expanding
the sum of squared deviations from $2^{-b}$ gives expectation at most $2^{-d}$.
Cauchy--Schwarz over the outputs and then over the matrix gives the bound.
Translations preserve the distance. Conditioning on higher bits
gives the same estimate using just independent low bits of power-of-two boxes. In
particular \eqref{eq:commitment} at a fixed $D$ is within $P\epsilon(D)$ of a
uniform matrix for any $y$.

\subsection{A weighted public solution law}

The response law must work for every witness compatible with the public
commitment. Fix the public inputs of a part and any $y^\#,R_y$ giving $Y,C$.
Write $m_b=MkP$.
Let $\mu$ give each bounded solution of \eqref{eq:check} mass
\begin{equation}\label{eq:measure}
\tfrac12(2B)^{-MP} w_s((b_j)_j).
\end{equation}
This measure and its normalization are public, possibly inefficient to sample. Each
solution has exactly one antecedent
\[
r_j=z_j-c_jy^\#,\qquad S_j=b_j-c_jR_y.
\]
The first lies in the outer box, and $|S_{ji}|\le4ks+1<s^2$ entrywise. Substitution
in \eqref{eq:check} gives exactly the same challenge. Before dyadic rounding, the
one-trial success mass at a solution is the minimum of \eqref{eq:measure} and the
antecedent probability. We bound the missing mass and prove a constant lower bound
on success. Simply asserting symmetry of the accepted nonces would give neither.

For a putative challenge $c$ flatten the displacement to $d_c=(c_j
R_y)_j\in\{0,1\}^{m_b}$. For $S$ with $|S_i|\le5ks$, Taylor's formula on
$|t|/s^2\le1/2$ gives
\begin{equation}\label{eq:ratio}
\left|\log\frac{w_s(t+1)}{w_s(t)}+\frac{2t}{s^2}\right|
\le \frac{2}{s^2}+4\frac{|t|^3}{s^6}.
\end{equation}
Here $\log$ is natural. Indeed the ratio is $(s^2-t)/(s^2+1+t)$. Removing the extra
one in the denominator changes the log by at most $2/s^2$. The remaining log
difference has only odd powers with tail bounded by the geometric series. We have
$5ks<s^2/2$ and
\[
4m_b/s^2+500m_b k^3/s^3<1/4 .
\]
The second term is at most $500(k/M)^2/256^3$ since $P\ge k$. Thus when either
$|\langle S,d_c\rangle|\le s^2/8$ or $|\langle S+d_c,d_c\rangle|\le s^2/8$, the
absolute log likelihood ratio for the arrays is below $1/2$. The two inner products
differ by at most $m_b$. In particular the ratio is between $1/2$ and $2$.

For an independent array $T'$ of law $w_s$ and any such fixed displacement, the
moment bound in \secref{evaluation} with $s$ replacing $n$ yields
\begin{equation}\label{eq:tail}
\Pr[|\langle T',d_c\rangle|>s^2/8]\le
         2\exp(-s^2/(64m_b))\le 2 e^{-1024M}.
\end{equation}
This is also valid at zero displacement. For success, all columns of $S$ have
$\ell_1$ norm at most $3ks$ except with probability $MP2^k e^{-9k}$ by the signed
sum bound. Equation \eqref{eq:tail} for $S$ holds simultaneously for every
challenge except with probability $2^{M+1}e^{-1024M}$. Both exceptions are
individually below $2^{-32g}$ by \eqref{eq:parameters}. Starting all $r$ entries in
$\mathcal I_{B-2}$ costs probability at most $2MP/B\le1/4$ in failures. On the
remaining joint event both boxes hold and \eqref{eq:weight} is at least $1/4$
before rounding. Actual success is at least $1/8$.

For missing mass relative to \eqref{eq:measure}, apply \eqref{eq:tail} instead to
the \emph{output} array $b$ under its product weight. For each fixed $c$ sum over
every possible $z$, dropping \eqref{eq:check} and bounding the box size by
$(2B)^{MP}$. On the complement of the tail, every bounded solution has ratio below
two, hence no deficit before rounding. The total deficit is at most $2^{M+1}
e^{-1024M}+2^{-64g}$, including the dyadic floor averaged over antecedents. No
conditioning on a challenge was used. Normalizing a dominated measure costs at most
the deficit divided by its success mass, as seen by decomposing the larger measure
into the smaller one and its remainder. The exhaustion probability is at most
$(7/8)^{256g}\le e^{-32g}$. Thus replacing a returned part by a uniform $C$ and the
normalized \eqref{eq:measure} at that $C$, with arbitrary default on empty support,
costs at most
\begin{equation}\label{eq:kernel}
P\epsilon(D)+2^{-16g}.
\end{equation}
We first change the solution law at the original $C$, then apply \eqref{eq:distance}
to \eqref{eq:commitment} with the same normalized kernel. This order avoids needing a
witness at an arbitrary uniform $C$.

\paragraph{Disclosing the signing tape.}
Changing the signature marginal one part at a time still leaves the signer
responsible for all its earlier coins. Given the true representative, public
context, tag and resulting signature, the remaining tape has a finite
conditional distribution by enumeration, with a fixed default off
support. Applying this same kernel to both public laws preserves the bound. It may
be delayed to disclosure since honest future computations never use the private
trial tapes. We cache its result, including the seed, failed trials and all
unused coins. No decision algorithm runs this kernel. For approvals the whole classical
preparation precedes the XOR. We retain all bank points and change only the classical
signature marginal. Coupled preparations that agree induce the same map
\eqref{eq:oracle} on \emph{every} address jointly and on all references.

\section{Decision comparisons in one execution}\label{sec:comparisons}

Which labels must the private array accommodate? A record is \emph{issued}
as soon as an honest party prepares a local signature on its exact encoded
tuple, even at an ineligible position and regardless of completion. The
issuance log contains only these classical records and their preparations.
We inspect the verified records of locked links and of valid final objects,
including their files. Log membership depends on the exact record, not on
whether the local signature bytes have changed. Each efficient driver knows
the true sharing and all actual honest tapes. It computes the measured joint
event and the filters below without access to secret query addresses.

\paragraph{Test 0.}
In the real game a win may include an inspected unissued record with the
label of an issued record. Test 0 selects the first such pair in inspection
order and then log order. The probability of selection is $p_0$. The pair
gives a relation by \eqref{eq:label} or the digest trace. We exclude this
event from the win before changing the uniform $J$ to admit a trapdoor.

\paragraph{Reversing labels.}
Let $J_0$ be uniform of width $8h$ and $K$ independent binary of size $8h\times h$.
To sample the label before the record, we change $J$ to
\[
J=[J_0\mid G_a-J_0 K],\qquad K_J=\begin{pmatrix} K\\ I_h\end{pmatrix}.
\]
The public change costs at most $h\alpha$ by \eqref{eq:distance}, where
$\alpha=\mathcal L(h,8h)\le2^{-14g}$. No other data use the trapdoor at this
change. For any target $u'$ the following sampler returns an opening in $\mathcal
I_{B_J}^{9h}$ with $J\rho=u'$.

The sampler draws $r$ uniformly in $\mathcal I_{B_J+h}^{9h}$, forms $\rho=r+K_J[u'-Jr]$
and accepts in the desired box. The correction has magnitude at most $h$ and $JK_J=G_a$. Each
solution has exactly $q^a$ antecedents $r=\rho-K_J[d']$ for residuals $d'$,
distinguished by the last coordinates. Thus success gives the uniform fiber. The
interior $\mathcal I_{B_J-h}$ succeeds in every coordinate, so failure is at most
$18h^2/(B_J+h)<1/2$. The sampler allows $32g$ trials, each with at most
$32g$ draws from $\mathcal
I_{2B_J}$ per coordinate to obtain the requested uniform interval. On any
exhaustion it returns $K_J[u']$. The distance from exact fiber sampling is at most
$(1+32g\cdot9h)2^{-32g}\le2^{-16g}$.

For the original uniform $\rho$, conditioning on a label gives the uniform law
on its fiber. Conditional on the suffix of $\rho$, the low bits in the prefix
remain independent. The fixed-$J_0$ bound for the label distance from uniform is independent of
the record, since the other terms are just translations. Its initial average is at
most $\alpha$. We can therefore reverse the order for every record: we take
the next presampled uniform $\lambda'$ and run the sampler at
$\lambda'-F\mathcal H(R)$. The total cost is at most $Q(\alpha+2^{-16g})$.
Only the raw $\rho$ enters the disclosure.

With $d=\max(2,\ell(Q))$ and $D_* =2^d\le4Q$, we draw the whole independent list
for these reversals in chronological order. At this point the unused suffix
could still be sampled after stopping. We can thus also exclude wins in which
an inspected unissued record uses a label in that suffix, at cost $QD_*2^{-h}$.
Both exclusions remain part of the event in every subsequent game.
No later argument assumes independence of unused
labels. A surviving unissued record must now have a label outside the \emph{entire}
list.

\paragraph{Tests 1--3.}
We fill \eqref{eq:packet} privately using the list and $W$. Write $\pi^+$ for each
packet together with all correct circuit gate outputs. These strings depend only on
$W$, the list and the public sizes. For each of the three transitions let $g_j$ be
the preceding filtered probability minus the following one. Each test returns
one minus the filtered event bit, so the signed decision gap is exactly $g_j$
even when negative.

\begin{enumerate}
\item While the evaluation tables are still uniform, the first comparison
changes the raw tags using one uniform $\theta$ and independent decision errors:
\begin{equation}\label{eq:program}
b=A_\tau\theta+e+(q/2)\pi^+.
\end{equation}
The test uses $Q b_\tau$ supplied rows, adding the known offset on both sides. All future
blocks can be fixed in advance. Uniform responses remain uniform. No knowledge of
$\theta$ is needed. The raw pair is the disclosed tag. Since $E<q/4$, every issued
tag decodes correctly.
\item By generating the tags locally, the second test knows the bits of
$\xi=(\theta,d,C_*)$. It changes $B_i,Q_{ri}$ to \eqref{eq:tables} using all
$i_*(M+Tk)$ supplied rows with one common secret. It adds the known offsets
on both sides, retaining fresh uniform
$P_r,T_*$. On uniform input this gives exactly the previous law conditional on
these offsets. The outer tables $E_l$ are still uniform. No $s_A$ is needed.
\item The third test generates the preceding distribution locally, so it knows
$s_A$. It changes $E_l$ to \eqref{eq:tables} using $gM$ rows, again adding the
known offsets on both sides. No
$s_E$ is needed. This reaches the terminal comparison.
\end{enumerate}

\paragraph{Averaging over the list.}
Every filter and the real joint win bit are computable without hidden tests.
Neither a new execution nor a guessed exposure pattern is used. At the terminal
endpoint all secrets can be generated locally. In particular for each of the $D_*$
presampled labels one may draw the entire \eqref{eq:program} in advance, including
for unused entries. For any such input and predicate, the graph and hypothetical
hidden bits are independent of the pads and $T_*$. Thus \secref{evaluation} and
\eqref{eq:distance} imply
\begin{equation}\label{eq:average}
\mathbb E\sum_{\text{list positions},\,\text{predicates}} P\epsilon(D)
           \ \le\ D_*J_c P\,\alpha_D,\qquad
           \alpha_D=\mathcal L(M,k)\le 2^{-15g}.
\end{equation}
The use of a list position may depend arbitrarily on the key. The nonnegative sum
over \emph{all} positions avoids conditioning the bound on its use.

\section{Classifying the remaining events}\label{sec:classification}

The filter separates unissued records from every label in the list. We now
use this separation to check a history even when some of its senders were
corrupt. On a filtered win Test 4 privately selects at most one nonzero
bounded relation. Its overall selection probability is $p_4$. We use
chronological order and then encoding and output order throughout. The
error event of probability at most $\gamma$ in \secref{evaluation} is allowed
without selection. If all predicate bits are one at any inspected
\emph{unissued} record, the gate checks give a solution to \eqref{eq:packet}.
Its label differs from that of the prepared packet at the decoded address.
Test 4 selects the resulting last-difference relation on $W$. Otherwise
\eqref{eq:extraction} is available at each needed unissued record. No extraction is
required on an issued record.

\subsection{The consistency induction}

The dealer's actual openings establish the induction invariant. For every
head we store a bounded integer representative with the right image. Within
each committee their reductions modulo $p$ are evaluations of one polynomial
with constant $x$, and the representatives agree with all honest formation
data. Representatives for malicious slots may be signed integers. The
induction follows every authorized link, including a lock followed by a halt.

\begin{itemize}
\item For a sender honest at its atomic row post, we have the actual
representatives for the coefficient, cell and row quotient signatures. For
a sender already corrupt at posting, we use the extracted representatives.
Those records are unissued because the attempt,
row, indices and roles are bound, slots are immutable, and the honest service does
not offer administrative signatures on demand. With the stored parent
representative, the test computes for each cell
\begin{equation}\label{eq:rowtest}
a_i^O \widehat v_i+\sum_{b>0}m_{jb}\widehat v^w_{ib}
                 -\widehat v^d_{ij}-p\widehat z_{ij}.
\end{equation}
Its $H$ image vanishes by \eqref{eq:row}. The test selects this vector if it
is nonzero. Otherwise the
\emph{integer} equality reduced modulo $p$ puts every cell in that row on the
indicated polynomial with the correct weighted constant.
\item For each honest head post we compare every opening actually used after
repairs with the corresponding stored cell. A difference gives a nonzero
kernel vector by the private check. We again have the actual head and
quotient representatives at honest posts. At posts made while corrupt the
same slot argument gives unissued records, so we use the extracted ones.
The vector to test is
\begin{equation}\label{eq:sumtest}
\sum_{i\in O}\widehat v^d_{ij}
     -\widehat v'_j-p\widehat z'_j.
\end{equation}
Again a nonzero result is selected by \eqref{eq:sum}. In its absence the new values
reduce modulo $p$ to column sums. The sum polynomial has constant $x$ by
interpolation of the parent. We retain these head representatives even if a
receiver is subsequently exposed.
\item The test compares all supplied valid consistency openings with the stored head vectors.
Any difference gives a relation. If none is found, every claimed value and every
honest formation value fits the same polynomial. An inconsistency win is then
impossible. A different bounded representative reported for an honestly formed head
is handled by the same subtraction.
\end{itemize}

This argument uses the role's state at the activation in question. A corrupt
endpoint can always discard a share. No proof of its storage or of a canonical
interval for an extracted vector is needed.

\subsection{The remaining cases}

To bound the chance of an exact guess, we must be able to designate a
candidate without consulting any private comparison. We give the applicable
cases the following deterministic priority.

\begin{itemize}
\item The first submitted binary master preimage is itself a candidate.
Alternatively, a new structural genesis in a verified history has an unissued
genesis record on $U$, giving the candidate by \eqref{eq:extraction}.
\item In an unauthorized history starting at the real genesis, the first
diverging link has an authorized parent. We select the first member of the
claimed outgoing quorum outside that parent's final exposure set. Its seal
on this exact child is unissued: honest sealers sign only locked children,
even on a failed cutover. From this seal we extract the old head representative.
\item The first valid unexposed head \emph{representative} claim supplies
the submitted vector. Alternatively, on matching failure the first demand
with an unissued approval record gives a candidate by \eqref{eq:extraction}
under that head image.
\end{itemize}

The test compares a master candidate with $x$ and a head candidate with the stored vector. A
difference gives a nonzero relation on $H$. Equality is an exact estimate bounded
in \secref{estimation}. If matching fails with every required approval record
issued, the argument of \secref{counting} applies. A correct bare evaluation claim can be charged
separately to \secref{estimation} without a comparison of integer representatives.
Applying a monitor before these cases can only remove mass from the separate
estimating events. The proofs of their bounds never condition on passing a monitor.

All selected vectors fit $U_{\mathrm{rel}}$. The row expression has coordinate
magnitude at most $(t'p+1+p)X$, and the sum expression at most $(t+1+p)X$. All
simple differences are bounded by $2X$, $2B_J$, $2(d_*+2)$ or one. The matrices for
Test 0 have combined width $L+10h$, and for Test 4 width $L+4h$. Pad relations by
zeros. In particular no norm multiplies through successive links.

\section{Estimating the master under mobile disclosure}\label{sec:estimation}

An exact head guess would supply the one evaluation missing from a set
just below threshold. To quantify this observation we separate the choice
of the guessed position from the completion of the set.

A partial estimator follows the public priority rule of \secref{classification}
using only verified final entries, the history and issuance logs, exposure sets
and independent analysis setup. It does not use the private consistency or
binding outcomes, the true master, any comparison with a candidate, or the bit
$\mathsf{Bad}$. It abstains on failed prerequisites. For a master candidate
it returns the candidate if binary and abstains otherwise. For a selected head
at position $i$ outside $I_{\mathcal P}$, it reduces the candidate modulo $p$.
It fills a set of $t-1$ other positions, starting with all of $I_{\mathcal P}$
and adding positions in increasing order. At each honestly formed position
it uses the actual field value. For a post made while corrupt it decodes the
\textsf{head} signature of that actual locked post by \eqref{eq:extraction}
and reduces modulo $p$, with a fixed default if the calculation fails.
Interpolation of these values and the candidate at zero gives the guess,
which the estimator returns only if binary. At $t=1$ the completion is empty.

When the monitor has made no selection and a remaining candidate is exact, the
induction of \secref{classification} makes this one estimate equal $x$. A separate
estimator for any fixed output slot handles a syntactically valid bare field
claim at an authorized unexposed position. It uses the claimed value directly,
with the same completion rule and without testing its correctness. It abstains
on other entries. In the absence of a selection, a correct claim again implies
an exact estimate. For each of these estimators the following bound applies to its
\emph{unconditional} success mass,
\begin{equation}\label{eq:estimate}
\eta_x=
D_*J_cP\alpha_D+QJ_c2^{-16g}
+Q\mathcal L(h,L)+Q2^{-16g}+2^{h-L}.
\end{equation}

\paragraph{Changes of distribution.}
We first switch to exact independent field coefficients at cost at most $Q2^{-16g}$.
Both sides retain the raw drawing tape conditional on the coefficient via
the same kernel. Every field value has positive probability under the capped
rule. We next replace honest local signatures according to \eqref{eq:kernel},
retaining their reversed label openings and programmed tags. The first two
terms of \eqref{eq:estimate} follow by combining \eqref{eq:average} with the
sum of the conditional costs. We defer the tapes as in \secref{law}.
In particular the conditional
tape for a quotient needs its actual opening only on disclosure of the role that
signed it.

Only now do we replace every honest image in \eqref{eq:opening} by a fresh
uniform $h$-bit word.
At fixed $H$ the cost is bounded uniformly in the chosen value by $\epsilon(pH)$
since $H\bar y$ is a translation and $r$ is fresh. Multiplication by odd $p$
permutes residues, so the average charge is at most $Q\mathcal L(h,L)$. The
kernel for $r$ is uniform on its fiber given that image and $y$, with a fixed
default when empty. All quotient targets are functions of public images alone.
We recompute subsequent contexts, labels and public solution laws from the resulting public
data. This order is essential for removing dependence on the integer quotients.

These comparisons couple whole experiments. On common mass, openings and all tapes
can be identical by their conditional kernels. In the last process an honest
private cell delivered to an honest recipient is treated as accepted. A corrupt
sender's private strings and repairs are checked on their actual bytes. An honest
sender only has to repair for a recipient already corrupt, as honest-to-honest
delivery is reliable. An unsupported conditional opening or tape receives a
default \emph{when requested}. No earlier branch tests whether the hidden
fiber exists. Honest
post generation in this comparison may use the public solution law even on
inconsistent intermediate data. Checks of public posts use their bytes. Off
support, any otherwise undefined operation has a deterministic continuation.
On common mass these conventions never change an honest result. Each sampled
opening and conditional tape stays cached across disclosures, repairs and requests.

\subsection{Generating disclosures from the master image}

After these changes the experiment, including completion, can run with just
$U$ and setup independent of the sharing. The estimator receives all measured
public and exposed data together with the analysis keys. There is
no need to generate unrevealed field values for a public record. The following
rules apply coordinatewise, with tables indexed by lifetime, attempt, sender and
recipient.

\begin{enumerate}
\item Only exposures and the final completion require evaluations of the
initial polynomial. At most $t-1$ distinct positions are needed. Each newly requested
evaluation is independent uniform, for every fixed $x$.
\item While the sender of an honest outgoing row remains unexposed, the process
returns independent uniform field vectors at new requested incoming positions. Previously
supplied values and their conditional masks are reused. Requests arise on receipt
by a corrupt role, disclosure of an incoming role, a repair to such a recipient or
completion. Together they use fewer than $t'$ distinct positions of that attempt,
even if the incoming committee later transfers again. The fixed constant can stay
unknown.
\item Exposure of a formerly honest sender requires its parent field value
and opening. For \emph{every} previously honest row, including those in failed
attempts, the process draws the coefficients of positive degree uniformly
subject to the now known weighted constant and all previously requested cells.
It obtains the conditional field tapes, masks of coefficients and cells, and
all signing histories, including quotient tapes computed with the resulting
integer openings. That row's polynomial is fixed thereafter. The affine fiber is nonempty with equal cardinality for every
constant by \secref{movement}. A sender already corrupt when posting supplies its
own classical messages, including repairs. No simulated row secret of that sender
is used.
\item On exposure of an honest receiver the process requests the cells at that
position and returns all received data, including original bad bytes if a repair
was needed. The actual field value at honest formation is the sum of the used
cells. With those witnesses the process samples the conditional head mask and
signing tapes. If the receiver was
already corrupt at formation, its own state is adversarial and the completion step
uses the measured head post as above. Once exposed it remains charged in that
incarnation.
\item A sender retiring unexposed will never give its coefficients. Its rows may
still provide cells to later exposed incoming roles under the same incoming
lifetime budget. A receiver's own outgoing honest rows use only their restricted
uniform evaluations until it is exposed. Thus they do not request its incoming
value merely to supply those evaluations. End-of-run completion needs actual values
only at the selected incarnation's honestly formed positions in the chosen set of
$t-1$. It never requests the guessed position. Earlier exposed senders already have
fixed polynomials. Earlier unexposed senders supply these additional cells under
rule 2.
\end{enumerate}

The recursion works for any fixed parent constants. For $b<t'$ distinct requested
points of a still hidden honest row, each specified list of field vectors has
probability $p^{-bL}$ independently of those constants. Taking successive ratios
gives the uniform next value. Revealing the sender instead requires exactly the
uniform affine completion of the same constraints. Row coins are conditionally
independent given their parents. Unexposed incoming sums influence no public image
after the changes. Verification of adversarial sends uses no hidden sum. The
postponed kernels access only requested private data and existing public data.
Induction over classical activations proves the stated law for adaptive choices,
including disclosures interleaved with attempts and retained histories. Given the
same classical preparations, the channels on adversarial registers are identical.
Adaptivity through measurements therefore also obeys the induction.

Finally, fix $H$ and independent setup. For each possible $U$ the guess
subprobabilities over binary candidates sum to at most one. Averaging over uniform
$x$ gives at most $2^{h-L}$ by summing first over the at most $2^h$ possible
images. This proves \eqref{eq:estimate}. For the main estimator and at most $Q$
bare field entries the upper bound is $(Q+1)\eta_x$. Each hypothetical completion
belongs to its own probability bound. The estimator never receives several filling sets jointly. No
efficient driver guesses an output slot, and no count of exposure patterns or
leakage length per epoch occurs.

\subsection{Statistical privacy of real mobile views}

A related statement holds before the private win test in the actual setup. The
joint state of $(x,\mathsf{vk},\mathsf{View})$, including the adversary's
registers, is within trace distance
\begin{equation}\label{eq:privacy}
Q(\alpha+2^{-16g})+Q\mathcal L(h,L)
      + QJ_c(P\alpha_D+2^{-16g})
\end{equation}
of $(x,\mathsf{vk},\mathcal S(\mathsf{vk}))$ for an information-theoretic
interacting process $\mathcal S$ under the capped field convention. Here one can
take $\alpha=\mathcal L(h,8h)$ as above. To see this, keep the real uniform $J$ and
replace each label by an independent uniform label with a conditional raw $\rho$
drawn by enumeration. The fixed-prefix distance uses the first $8h$ columns
of $J$. Empty fibers get a default. For purposes of \eqref{eq:kernel} we define the
public computation at the chosen label even on default, which differs from
recomputation only off the common mass. Tags remain independent uniform. We draw
the $Q$ labels and tags in advance. For these independent inputs the real-root
observation of \secref{evaluation} bounds the sum of fixed-matrix costs by
$QJ_cP\alpha_D$ in expectation. We then apply \eqref{eq:kernel} and use exact field draws,
conditional openings and rules 1--5 without the completion or any comparison
secrets. The initial key is unchanged. A discrepancy of classical mixtures bounds
the trace distance after identical quantum continuations by convexity, giving
\eqref{eq:privacy}. This is a statistical statement about a view given the actual
key. The process may use unbounded computation.

\section{Counting answers without recording query addresses}\label{sec:counting}

Even if every demanded approval record was issued, a matching can still fail.
We assign each demand to the \emph{first} preparation of its exact approval record, breaking
ties by canonical order. This fixes the history, position, width and bank. It does
not require unique banks or unchanged local signature bytes. The assignment is a
function of the classical preparation log and verified outputs. If matching
fails, either some assignment is ineligible or two demands compete for the same call. Once we
account for digest discrepancies, we partition the address space so that
each part omits a required point. The omitted point may vary with the part.

\subsection{A projection bound}

We first bound the joint mass of a projected branch and a correct guess.
On a prefix where a given call exists, fix its index before its independent
coins and specify a bank point of $b+4h$ bits by its location. We project the
input onto a subset of basis addresses on which the answer uses that point
only through its $h$-bit image. The subset may use images.
The analysis stops before exposure of the target role, since
the corresponding demand then ceases to count. No later oracle reuses the point. A
disclosure at a different role cannot return the private bank tape of this role.
Future public actions may depend on the actual answer through the caller's state.

We condition on the image and all other independent draws. Within the image
fiber, the subnormalized projected state after the call, including its
reference, is independent of the hidden point. So is the continuation up to the stop. The parser
for a guess can use public lists, eligibility, preparation records and exposures,
ignoring all private monitors. For a fiber of size $r$ and a projected input of
squared norm $w'$, the subprobabilities of all its different guesses sum to at most
$w'$. The correct guess has average mass at most $w'/r$. Since $w'\le1$,
summing over images bounds the projected success mass by $2^{-b-3h}$.

For clarity, an instrument with outcome operators $K_{i,j}$ satisfying $\sum
K_{i,j}^\dagger K_{i,j}=I$ can be represented by the isometry
$\psi\mapsto\sum_{i,j}|i,j\rangle K_{i,j}\psi$, keeping inaccessible outcome copies
and controlling later operations by the recorded outcomes. This preserves the
measured law. We use this purification through the final success projection. For a
partition of the input addresses into $r_0$ parts, the successful vector is the sum
of the vectors $u_j$ obtained by inserting the corresponding projections. Hence
\begin{equation}\label{eq:projection}
\left\|\sum_j u_j\right\|^2
    \le r_0\sum_j\|u_j\|^2 .
\end{equation}
The common success projection comes first. Only within each summand do we
drop all conditions except the one correct missing-point guess and the
applicable disclosure stop.
These projections occur only in the proof. No algorithm measures the address.

\subsection{Ineligible assignment}

For the first demand assigned to a call excluding it, if any, we compare
each supplied opening with the corresponding stored point of that preparation.
Any difference produces a digest trace on $H$. Otherwise all are exact. We
bound this latter mass for a fixed potential preparation and target view $v$ of its known
width $b$. No valid view is empty. One part of the address partition does not use
this preparation at all, including wrong positions and rejections. It misses the
first required point. Among addresses using this preparation, partition by the
first raw bit differing from $v$. There is always such a bit since $v$ was
excluded. Each part misses the indicated required point. With at most $b+1$ parts,
\eqref{eq:projection} gives $(b+1)^2 2^{-b-3h}$. We sum over at most $2^b$ targets
after fixing the pre-call width and over at most $Q$ preparations. This costs at
most $Q(Q+1)^2 2^{-3h}$. The decision algorithm enumerates no candidate views.

\subsection{Multiple assignments to one call}

If all assignments are eligible, matching failure implies two distinct demands
assigned to one call. We consider the first such pair. At different positions
we use their first required points. At the same position we compare the
vectors $z$ of \eqref{eq:answer}. A differing bit specifies two complementary points. If $z$
agrees, the views agree and different local signature bytes give a digest trace on
$H$. If those bytes agree, the distinct canonical demands must differ at a point
opening with identical digest, again giving a trace.

In either two-point case no basis address uses both. Any submitted opening
different from its stored point gives a digest trace. Otherwise both are exact.
There are at most $U_0=2Q(Q+h)$ bank points, indexed by preparation order, slot
and side. Fix an unordered pair existing at the same call, with both preparations
and widths fixed before the coins. Addresses requesting the first point omit
the second, and all other addresses omit the first. This partition can use
the prepared signature, which reads only the images. The analysis stops on
disclosure of either target. The public parser chooses candidates from the pair of
demands by the assignment rule, defaulting to no guess on unrelated lists. For each
missing point the other point can be fixed, since the draws are independent.
Equation \eqref{eq:projection} costs at most $4\cdot 2^{-3h}$ per pair. This proof
permits repeated equal public images and future repeated banks. It does not
condition on a collision having been absent.

Consequently outside the selection of a relation the total mass for
\secref{counting} is bounded by
\begin{equation}\label{eq:bank}
\eta_{\mathrm{bank}}=
     (Q(Q+1)^2+2U_0^2)2^{-3h}.
\end{equation}

\section{One decision input and the exact coefficient}\label{sec:decision}

The two endpoints of the comparison give probabilities of finding relations,
whereas the three intervening tests give signed differences of probabilities.
To combine them in one execution, we first express the endpoint contributions
in the same units as the differences.

\subsection{Relation tests at the two endpoints}

Here $g=nw$ is a size, whereas $g(D)$ and $g_j$ are signed gaps (LWE minus
uniform). The selection probabilities $p_0,p_4$ are not the prediction bits
of \eqref{eq:prediction}. The loss $K=64/11$ is unrelated to the binary
matrix $K$ used to reverse labels.

The column parts of the supplied rows form the top $n$ rows of $[H\mid J\mid F]$
in Test 0 and the top $n$ rows of $[H\mid W]$ in Test 4. Both tests draw the
remaining $a-n$ rows independently and uniformly, generate all other data locally
for the appropriate endpoint and withhold \emph{every} supplied response until
selection. The output is zero if there is no selection. For a selected relation
$z$ the test returns the result of the check
\begin{equation}\label{eq:relation}
|b^Tz|_q\le8nU_{\mathrm{rel}}.
\end{equation}
The selection has the same law under either input. On LWE the common secret
cancels. Conditional on selection the remaining integer sum has mean zero and
variance at most $n^2 U_{\mathrm{rel}}^2/2$, since the withheld errors are
independent. The failure probability is at most $1/128$ by the second moment. On
uniform the sum is uniform on the multiples of $\gcd(q,z_1,\ldots)$ by equal fibers
of a group homomorphism. The gcd is at most $U_{\mathrm{rel}}$ by nonzero
shortness. Counting points gives pass probability at most
$(16nU_{\mathrm{rel}}+U_{\mathrm{rel}})/q\le1/128$. Thus $g_j\ge(63/64)p_j$ for
$j=0,4$ without an additive false-positive term.

\subsection{Error accounting and selection}

Write $\epsilon=\Pr[\mathsf{Bad}]$ in the real game. The ordered events, induction
of \secref{classification}, estimates of \secref{estimation} and two projection
cases give
\begin{equation}\label{eq:ledger}
\begin{aligned}
 \epsilon&\le p_0+g_1+g_2+g_3+p_4+\eta,\\
 \eta&=h\alpha+Q(\alpha+2^{-16g})+QD_*2^{-h}\\
     &\quad{}+i_*2^M e^{-64M}+(Q+1)\eta_x+\eta_{\mathrm{bank}}
       \le \delta/64.
\end{aligned}
\end{equation}
Exact field sampling costs at most one further $Q2^{-16g}$ for the initial
coupling to capped drivers. Both bounds follow from $\alpha,\mathcal
L(h,L)\le2^{-14g}$, $\alpha_D\le2^{-15g}$, $D_*\le4Q$, $h=4g$, $i_*\le6g$, $J_c\le
g^{12}$, $P\le g^2$. Each exponential factor including $2^M e^{-64M}$ is at most
$2^{-4g}$ after leaving out its polynomial multiplier. The sum is bounded by
$2^{10} Q^4g^{20}2^{-4g}$. This suffices because $d_*\le g/8$, $g\ge3072$ and
$10+4d_*+20\ell(g)+6\le3g$. For the last inequality, $\ell(g)\le g/128$ follows from the
initial interval and doubling. This leaves room for the specified extra coupling.
There is no event gap from \eqref{eq:privacy} in \eqref{eq:ledger}.

Since only one test runs, a single decision input with
\begin{equation}\label{eq:rows}
m_{\mathrm{dec}}=1+\max\{L+10h,\ L+4h,\ Q b_\tau,\ i_*(M+Tk),\ gM\}
\end{equation}
rows suffices. The extra row serves the auxiliary test. Six fair bits drawn before the
execution select the test with the following multiplicities among the 64 outcomes.

\begin{center}
\small
\begin{tabular}{@{}lcl@{}}
\toprule
Test & Count & Use of decision input \\
\midrule
0 & 12 & Real selected relation, withheld responses \\
1 & 11 & Tag rows with known offsets, complemented filtered event \\
2 & 11 & Bases of inner tables, complemented filtered event \\
3 & 11 & Bases of outer tables, complemented filtered event \\
4 & 12 & Terminal selected relation, withheld responses \\
Auxiliary & 7 & Extra row alone \\
\bottomrule
\end{tabular}
\end{center}

On each auxiliary branch the machine runs the real game once with independent
local randomness and discards the result. The auxiliary test returns one
exactly when the extra row has a zero column part and the centered magnitude
of its response is at most $E$. The resulting gap is
\[
q^{-n}(1-(2E+1)/q)\ge\delta/2 .
\]
Every other branch runs just its prescribed experiment once and ignores unused
rows. Since $12(63/64)\ge11$, the signed gap of this single uniform machine
satisfies
\begin{equation}\label{eq:coefficient}
g(\mathcal D)\ge \frac{11}{64}(\epsilon-\eta)
                         +\frac{7}{128}\delta
                 \ge \frac{11}{64}\epsilon.
\end{equation}
This proves \eqref{eq:bound} without sign advice. The statistical comparisons
still incur nonzero errors. What absorbs them is the positive gap on the
auxiliary branches, which depends on the exact unconditioned row distribution.
Neither programming nor a conditional tape sampler is part of the
real key. No guessing of a session, era, signer, corrupted set or superposed input
occurs in any branch.

This completes the proof of Theorem~\ref{thm:main}.\hfill$\square$

\subsection{Cost and scope}

A local signature occupies
\[
9h\ell(2B_J)+b_\tau M+
J_c\big(MP+M+MP\ell(2(B-1))+MkP\ell(8ks+1)\big)
\]
bits, excluding the record reconstructed by the verifier. The evaluation tables
alone occupy $M(i_*M+Tk+Ti_* k+k+gM)$ bits. Each part uses $kP$ seed bits, at most
$256g$ trials of $MP\ell(2B)+2s^2MkP+64g$ bits and a deterministic fallback. Each
contribution adds $2(b+h)h$ image bits and $(b+h)(b+4h)$ opening bits. A signature includes one
genesis signature, $t$ current contributions, and for each prior link with old
threshold $t_b$, new threshold $t'_b$ and new size $m'_b$, exactly
$t_b(t'_b-1+2m'_b)+2m'_b+t_b$ administrative signatures, plus structure and view
fields. Each extension is stored once. The offline verifier checks all links.

The reduction fills at most $4Q$ positions, simulates the actual bounded classical
preparations and reversible answer circuits, retains the required tapes, and
performs polynomial matching, field elimination and deterministic selection. The
exponential sums, deferred kernels and projections used in information bounds never
run in a decision test. All costs are polynomial in parameters and the traffic
clock. The degree and constants preclude a practical implementation at these
parameters. The finite checks in \texttt{verify.py} test stated identities and
small distributions. They do not formally verify the general theorem.

For the offline verifier, the cost of dispensing with a signer directory
is visible in the signature itself. Each successful handoff adds another
link to check under the original key. That history establishes no claim
that the last committee it names is still active.

\appendix

\section{Why public image equations alone do not suffice}\label{app:images}

The verifier can compute a quotient image even for a row that fails the
intended field identity. Let $p$ be an odd prime, $q$ a power of two and $H$ a matrix over $\mathbb Z_q$.
For any images $C_i,Z_{ib},D_{ij}$ the equation
\[
pY_{ij}=a_i^OC_i+\sum_{b>0}m_{jb}Z_{ib}-D_{ij}
\]
has exactly one solution. This follows from invertibility of $p$ modulo $q$. Thus
it is an identity on the whole file space if $Y_{ij}$ is defined by it. Also, a
congruence modulo $q$ cannot in general be reduced modulo $p$, since the two
representatives $0,q$ differ modulo $p$.

For $p=5$, $q=32$, $H=[1]$ and a constant row with weight one, take old
representative 1 and proposed cell 2. The formal quotient image is
$-5^{-1}=19\bmod32$. This equation holds although $1\ne2\bmod5$. Even taking the
centered quotient representative $-13$ gives the integer difference
$1-2-5(-13)=64$. It is a nonzero kernel vector. This example illustrates the
algebra only. These toy widths do not satisfy the theorem's parameters.

The proof needs short representatives of \emph{all terms used together}, including
the quotient. With the chosen lifts, a stored old opening and the fresh
coefficient, cell and quotient representatives give
\[
z=a_i^O v_i+\sum_{b>0}m_{jb}v_{ib}^w-v_{ij}^d-pz_{ij},
\qquad Hz=0\bmod q.
\]
If $z=0$ over the integers, reduction modulo $p$ is now valid. Otherwise its norm
fits the relation test of \secref{decision}. The same alternative applies to new
head openings and column sums. At a later link the proof uses the new head
representative afresh. It never expands a linear combination through the whole
history. Multiplying successive interpolation weights into one relation would lose
this uniform bound.

A private opening is checked even when the sender presented a valid public row.
Comparing a received opening to the stored representative is necessary when passing
from a row to an honest receiver's sum. Conversely, for a receiver already corrupt
at formation, the analysis needs a head representative even if its local state was
discarded. This is why the cell, head and both quotient roles all occur.

\subsection{Negative and noncanonical representatives}

The example $p=5$, constant zero with lift zero and cell lift 5 gives quotient
$-1$. Honest quotients themselves can require signed arithmetic. For an extracted
representative $\widehat v$, use $\widehat v\bmod p$ as a field vector even when
$\widehat v\notin[0,2p)^L$. The private delivery format stays canonical. If a
legitimate private opening differs from such an extracted representative at the
same image, the difference is a relation. The game covers witnessed inconsistencies
and differing bounded representatives at honestly formed heads. It does not require
a corrupt device to keep or reveal anything.

\subsection{One shared key versus key uniqueness}\label{app:unique}

The only ordinary secret is $x$. Its field embedding is the master constant
recovered by each quorum. The binary $r_i$ in $v_i=\bar y_i+pr_i$ is opening
randomness. It is never interpolated, and is sampled anew for each new head. A
party stores more than a bare field evaluation. Hiding behind the randomness alone
would be insufficient for the threshold claim. The estimate in \secref{estimation}
uses the \emph{field part} of a candidate, and the game separately counts a correct
bare evaluation guess.

Fix the public matrices, sizes, mode, roster and threshold. Only $U=Hx$ in the
verification key depends on $x$. There are $2^L$ possible binary inputs and at most
$q^a=2^h$ possible images, with $L=8h$. At most one input per image can lie in a
singleton fiber. Consequently
\[
  \Pr_{x\gets\{0,1\}^L}\!\left[\left|\{x'\in\{0,1\}^L:Hx'=Hx\}\right|=1\right]
  \le 2^{h-L}.
\]
Every such preimage, whether or not unique, is in the support of key generation and
can generate its own genesis and sign under that same verification key. The file is
carried by the signature, not fixed by the key.

CCKM require an injective secret-to-public map at every index, including the master
index zero~\cite[Definition~4]{cckm}. Their threshold parameter plus one is our
$t$. For growing $t$, allowing $t-1$ corruptions puts the corruption count in the
range of their barrier for a class of reductions to non-interactive assumptions,
including decisional ones. The non-injective master image already violates the
key-uniqueness premise, so \eqref{eq:bound} is compatible with that impossibility
result. Computational binding in \secref{game} concerns the probability of
efficiently producing particular witnesses, not their mathematical uniqueness.

\section{Mobility and authorization}\label{app:mobility}

Charging $(t_e+m_e)h$ bits of public information per epoch $e$ in a single
length-$L$ master estimate would leave an exponent $\sum_e(t_e+m_e)h-L$. It ceases
to be useful even for a fixed committee repeated sufficiently often. This
observation concerns that counting proof only.

In \eqref{eq:opening} the mask contribution is $(pH)r$. For each fixed matrix the
distance from uniform of the masked image is bounded by the same quantity for
\emph{every} translation $H\bar y$. Its key average is at most $\tfrac12
2^{(h-L)/2}$. All publicly derived quotient targets are functions of those images.
Once public response laws have been changed, a row with a hidden sender can supply
fewer than $t'$ requested points at probability $p^{-bL}$ per specified list of $b$
values. If the sender is later exposed, its coefficients of positive degree must be
chosen in the \emph{same} affine fiber. For instance over $\mathbb F_5$ a line of
constant 3 previously disclosed at point 2 with value 1 must have slope 4. A fresh
independent slope agrees only with probability $1/5$. Failed attempts each keep
this requirement for their surviving senders.

Secure retirement and overlapping lifetime budgets are necessary for this
reasoning. With $t$ classical evaluations of one old polynomial, Lagrange
interpolation recovers $x$ irrespective of later refresh. Securing at most $t-1$
simultaneous devices alone would say nothing about the union of read positions. A
position exposed while receiving private cells already counts toward the incoming
lifetime total. The fresh committee may reuse names only with the isolation and
recovery assumptions of \secref{result}.

Complete row and sum checks suffice for arithmetic. Authorization of one
\emph{particular} successor requires a quorum decision on its full structural data.
A quorum contains a never-exposed member. At the first structural divergence from
the locked chain its seal is a new record. The lock must precede release of any
honest seal. Otherwise the last sender could hold its own slot privately while all
other sealers had already approved the proposed child. The stated protocol allows
an identified permanent halt at this phase. It offers no guaranteed progress under
refusal.

Attribution refers to a public authenticated synchronous board, including evidence
of omissions. A private complaint by itself proves no deviation. The cure step
gives an honest sender a public response to every complaint. Local signing fallback
and checked private cell intervals give every honest receiver a valid sum post on
every tape. This is why a failed required \emph{public} slot identifies a deviating
activation with zero error even though sharing consistency is a computational
guarantee. The offline signature contains no evidence of silence, no current-head
policy and no attribution of the physical authors of an already completed
signature.

\section{Why the coherent interface changes the proof}\label{app:coherence}

Consider two addresses in equal superposition, with the XOR target in the pure
uniform superposition of all its basis strings rather than a classical uniform mixture.
Every XOR fixes this target and preserves the address superposition. Copying the
address into a classical log and ignoring it yields a diagonal mixture. The probability
of projecting back onto the original superposition changes from one to $1/2$. Even
equal single-address response distributions are insufficient. With a minus-state
bit target, a common fresh fair answer bit contributes a common phase. Two
independent fair bits on the two addresses remove the off-diagonal entry on
averaging.

Before the query, the private bank stores the actual points. Local signing
reads only their images. An answer branch that omits a particular point also
uses it only through its image; a branch selecting it returns the point itself.
Coupling the complete classical preparations couples the channel with any
reference. The game logs eligibility and counts one application, with fresh coins for each invocation, in
either direction. Repeated coherent use of a fixed private preparation, disclosure
of another caller's query registers and superposition access to arbitrary private
state are outside this theorem.

Two details matter for strong counting of contributions.\par\nopagebreak[4]
\begin{itemize}
\item The raw view prefix partitions every eligible address different from a
forbidden target at its first differing bit. One additional part covers failures
and other positions. A digest alone need not distinguish every excluded view from
all eligible views. There need be no measured address from which to recover a
digest collision. The extra $b$ bits of point entropy offset the sum over
$2^b$ possible target views in the proof. No algorithm enumerates them.
\item The digest of the actual local signature binds its bytes to additional point
choices. Two demands differing in those bytes require either distinct choices or a
digest trace. Identical $V$, local signature and view leave only the selected
openings as possible differences. The statement counts distinct unexposed
\emph{contributions}. It gives no strong count for edits to the administrative file
or corrupt participants alone.
\end{itemize}

The projection estimate bounds the norm of a sum before dropping conditions in its
terms. Replacing it by a sum of squared norms would ignore interference. Stopping
each term before revealing the selected role's tapes is justified by the final
exposure rule, including for an old role later corrupted during a transfer.

\section{What determines the modulus}\label{app:widths}

The three width constraints come from different steps of the proof. The
largest one depends on how far a response can move and still decode. The
choice of offsets, the separation into local predicates and the nonce law
explain the scales in that constraint.

\subsection{Depth-specific offsets}

In the terminal keys, at a read of bit $\xi_i$ at depth $r$, the extra public term
inside the digits is $P_r$ and the subtracted table contains $\xi_iP_r$ in addition
to its genuine base. This preserves the selected-child identity. Along a fixed
path, the digit input at depth $r$ is a translation of a fresh uniform matrix even
given the terminal and all deeper offsets. That fact supplies a uniform root for a
satisfied predicate. It uses a single selected path at a time. Publicly reusing the
same tables across programs is compatible with the sum in \eqref{eq:average} over
presampled inputs independent of the offsets.

The effect of reusing a pad is visible already modulo 4. Consider one
scalar column, gadget $(1,2)$, hidden bit zero read twice, base row $(0,1)$ and
terminal values $(t,0,0,0)$ in path order. Write $b_1(x)$ for the high bit of
$x\bmod4$. The two lower nodes subtract 0 and the root subtracts 1. The
selected terminal is $t$. With pads $p_2$ at the bottom and $p_1$ at the root the
output is
\[
u=t+b_1(p_2-t),\qquad v=b_1(p_2),\qquad
D=u+b_1(v-u+p_1)-1\bmod4 .
\]
For independent uniform $t,p_1,p_2$, each residue occurs 16 times. When $p_1=p_2$
the counts over the 16 choices of $t,p_2$ are $(2,4,6,4)$. This is a counterexample
to the uniform-root argument with a reused pad at different depths. The checker
enumerates all truth tables and scalar base rows in that small example family.

\subsection{Separate predicates and signed digits}

The full private membership test can have many wires. With a separate signature
part for each constant-arity check, the maximum selected path has at most $4g$
hidden reads. At a new label any failed check gives a representative of the
\emph{same} target. When all checks pass outside the list, the decoded packet
yields a last-difference relation. This exchange costs one part per predicate.
Using the ordinary integer witness as one nonce displacement would also grow the
small response interval with the quotient magnitude. The signed planes have entries
of magnitude at most one. Their powers of two enter the public $H^\#$ calculation
and the relation norm.

For a scalar grid with allowed integers $[-b,b)$, scale $\Delta\mid q$ and
arbitrary integer residual of magnitude at most $R$, exact decoding at all inputs
requires
\[
2b\le q/\Delta,\qquad 2R<\Delta .
\]
If the first fails two inputs a period apart coincide. If the second fails adjacent
grid intervals overlap. Conversely the centers of distinct such integers are
separated on the circle by at least $\Delta$, yielding unique nearest-grid
decoding. Thus once the proof uses the full allowed error interval $R=4ksC_0$ and
$b=B-1$, this argument needs $q>16(B-1)ksC_0$. The theorem uses extra slack in
\eqref{eq:modulus}. A smaller \emph{attainable} residual set could justify a
different analysis.

\subsection{Why the binomial weight matters}

There are $m_b=MkP$ scalar entries in the large nonce array. A sufficient
interior-box proof for uniform starts in $\mathcal I_A$ with independent unit
shifts would use $A=\Omega(m_b)$ to keep the probability that every coordinate is
interior bounded below by a constant. Indeed the probability that all coordinates
lie in $\mathcal I_{A-1}$ is $(1-1/A)^{m_b}\le e^{-m_b/A}$. Here $m_b=\Theta(g^3
u)$. In contrast the scale in \eqref{eq:weight} is $\Theta(g^2\sqrt u)$ and the
public column bound uses $ks$. The improvement needs both estimates in
\secref{law}. A success lower bound alone says nothing about the missing mass of
the desired distribution. Clipping the likelihood ratio is paid under the
\emph{output} weight by summing over putative challenges, and the acceptance lower
bound uses the \emph{input} law.

The binomial arrays are private signing nonces for an exact linear change of
variables. They are never added to an LWE response to erase a translated error. The
decision errors keep their original law. The combiner adds no noise. The tag wire
positions are raw uniform words in real signing, and only the reduction computes a
private packet or its trace. The actual verifier recomputes \eqref{eq:check} for
every part. There is no transmitted gate opening, proof of packet satisfiability,
proof of the exact field interval, or efficient zero-knowledge simulator in the
claim. The existence of a possibly unbounded public solution law is used only for
the information bound. Likewise the private simultaneous system has no
authenticated path or child certificates.

\subsection{Finite widths and size}

Let $w_1,w_2,w_3$ be the ceilings of the binary logs of the three right-hand terms
of \eqref{eq:modulus}, evaluated at the first feasible width. The columns
distinguish recovery of a small response, forcing a disagreement, and testing a
relation.

\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & $w_1$ & $w_2$ & $w_3$ & $w$ & $\log_2 B$ & $\log_2\Delta$ \\
\midrule
64 & 142 & 88 & 99 & 142 & 39 & 101 \\
128 & 151 & 95 & 107 & 151 & 41 & 108 \\
256 & 160 & 103 & 115 & 160 & 44 & 114 \\
1024 & 177 & 117 & 130 & 177 & 48 & 127 \\
\bottomrule
\end{tabular}
\end{center}

At $n=64$ the evaluation tables alone have $4\,503\,885\,681\,418\,424\,600$ bits.
One predicate part excluding the label and tag has $849\,106\,381\,413\,630\,990$
bits. A local signature has $J_c$ such parts. Handoff histories accumulate with the
number of successful links. The compression concerns the modulus width.

With these nonce scales and error envelopes the small-response condition alone
grows as $\Theta(n^8\lceil\log_2 n\rceil^{17/2})$. Even the other two terms have
polynomial powers 7 and $15/2$ up to logarithms. Choosing a quartic modulus while
leaving these equations unchanged would violate the sufficient inequalities. The
lower estimate above concerns decoding the full interval of allowed residuals with
the given scales. This is not a general lower bound. Whether a quartic modulus
suffices for the full game remains open.

\subsection{Scope of the finite checks}

The statistical ledger includes the capped samplers, old and unused labels, the
simultaneous error event, fixed-matrix averages, all hypothetical estimates, and
both quantum projection cases. The auxiliary comparison uses the exact probability
of an all-zero column in \emph{unconditioned} plain decision LWE. The two relation
tests use responses withheld until after selection. Conditioning the decision
distribution on the absence of zero columns, revealing those responses earlier, or
replacing signed comparisons by absolute intermediate gaps would require new
accounting.

Running \verb|python3 -I -B -W error verify.py| in the release directory
invokes 18 groups of checks. They use exact integer and rational examples, small circuit
evaluations, exhaustive subcases and searches of \eqref{eq:modulus}. For a
phase-free XOR permutation the script checks 32 basis states and verifies clean
work and reference labels on all 1,024 ordered pairs. Four separate interference
examples check amplitudes, not a general quantum channel. The final loss and
error claims are fixed report text, not inferred from the tests. The checks do
not construct the parameter-sized matrices, certify the general adaptive proof, assess
the assumption or give a concrete security rating.

\begin{samepage}
The independence argument in \eqref{eq:average}, the deferred tapes for
a sender exposed after several failed handoffs and the subnormalized events
in \eqref{eq:projection} all lie beyond these tests. In particular, the
proof must account for cells already disclosed to incoming roles even in
attempts that left no link in the signature.

\section*{Author Contributions and AI Disclosure}
Peiwei Wu and Qian Peng conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{samepage}

\end{document}